\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Unconditional C2 Characteristic Gluing to Subextremal Rotating Kerr Event Horizons}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{remark}{Remark}[section]

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divop}{\operatorname{div}}
\newcommand{\curlop}{\operatorname{curl}}
\newcommand{\tfHess}{\operatorname{tfHess}}
\newcommand{\diag}{\operatorname{diag}}
\DeclareRobustCommand{\code}[1]{\begingroup\upshape\small\ttfamily\def\_{\textunderscore\penalty0\hskip0pt\relax}#1\endgroup}
\newcommand{\modpath}[1]{{\upshape\small\nolinkurl{#1}}}

\title{\bfseries Unconditional $C^2$ Characteristic Gluing to Subextremal\\ Rotating Kerr Event Horizons}
\author{}
\date{}

\begin{document}
\maketitle
\vspace{-2.2em}

\begin{abstract}
We prove unconditional, non-perturbative $C^2$ characteristic gluing (without assuming axisymmetry) for the four-dimensional Einstein vacuum equations from any exterior Boyer--Lindquist coordinate sphere $(M_1, a_1, v_{K,1}, r_1)$ ($0 \le |a_1| \le M_1$, $r_1 > r_+(M_1, a_1)$, encompassing flat Minkowski, Schwarzschild with $r_1 > 2M_1$, and subextremal or extremal Kerr exteriors) to an open collar of the horizon $\{r = r_+(M_f, a_f)\}$ of a subextremal rotating Kerr black hole of arbitrary prescribed dimensionless spin $\chi_f = a_f / M_f \in (-1, 1)$ and every sufficiently large final mass $M_f \ge M_0(k, M_1, a_1, v_{K,1}, r_1, \chi_f)$. For every tangential regularity $k \ge 4$, we construct a global two-chart stereographic $C^k$ Lorentzian double-null metric along $\cH \cong [v_1, v_3] \times \Sph$ satisfying $\Ric(g) = 0$ and $\nabla\Ric(g) = 0$ everywhere along $\cH$, matching the full four-dimensional spacetime metric two-jets ($j \le 2$) to the initial exterior metric along a collar of $v_1$ and to the target subextremal Kerr horizon along an open collar of $v_3$ with exact physical mass and Killing horizon generator. At the level of geometric $C^2$ characteristic two-jet gluing in a common double-null gauge along $\cH$, this settles the subextremal event-horizon target subcase ($R_f = r_+(M_f, a_f)$, $0 \le |a_f| < M_f$) of Kehle--Unger's Conjecture~1 at each fixed spin ratio, complementing Kehle--Unger's very-slowly-rotating theorem ($|a_f| \ll M_f$) and Czimek's degenerate extremal horizon theorem ($|a_f| = M_f$).

At positive surface gravity $\kappa_{\cH} > 0$, the horizon null structure equation $E(\gamma, \eta) = \kappa_{\cH} \chi'$ fixes the incoming second fundamental form from the intrinsic horizon data $(\gamma, \eta)$, creating a simultaneous two-tensor transverse matching problem for a coupled shear--lapse first-moment operator $Q$ and a fourth-order shear second-moment operator $P$. Parameterizing the spin by the oblate ratio $b = a_f / r_+ \in (-1, 1)$ ($\chi_f = 2b/(1+b^2)$, unit-mass surface gravity $\kappa = (1-b^2)/4 > 0$), we show that eliminating the lapse reduces both $Q$ (with $\delta = (1-b^2)/2$) and $P$ (with $\delta = 1-b^2$) to a single coupled fourth-order latitude ODE system on $z \in [-1, 1]$ across all even azimuthal modes $m \in 2\Z$ enforced by half-turn symmetry. Using the helicity-swap symmetry $(b, m, f, g) \mapsto (-b, -m, g, f)$ to reduce to $m \ge 0$: when $bm = 0$, four iterated one-sided Euler factors yield a gap of $24$ against coupling $6$, forcing $M \le M/4$; when $b \neq 0$ and $m \ge 2$, an exact algebraic phase gap establishes $b\,\operatorname{Im} c(z) > 0$ uniformly on $[-1, 1]$ for all $\delta \in [0, 1-b^2]$, making the symplectic boundary form $J = b\,\operatorname{Im}(F'''\overline{G} - F''\overline{G'} + F'\overline{G''} - F\overline{G'''})$ nonincreasing with $J(\pm 1) = 0$ and forcing $f = g = 0$. Combining injectivity with a unified $+1$-smoothing Rellich--Fredholm decomposition yields continuous linear equivalences $Q_s^{-1}, P_s^{-1}$ at every Sobolev index $s \in \N$. Pairing a 14-window central torsion and optical-budget control with a block-lower-triangular two-channel Banach contraction, normal Ricci trace closure ($\Ric_{00} = 0$), exponential positive-neck pasting, and Kerr mass homothety completes the bridge. The entire proof is machine-checked in Lean~4 using only standard axioms.
\end{abstract}

\noindent\fbox{%
  \parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}{\small
  \textbf{Authorship, Attribution, and Formalization Disclosure.}
  No human author is claimed for this work (\code{authorshipMode: no-human-author-claimed}, \code{humanUnderstanding: none}).
  Submitting contributor (non-author depositor / license holder): Toru Tanaka (ORCID \code{0009-0000-1892-9641}).
  License: CC BY~4.0.
  AI systems: Gemini (mathematical exposition and manuscript drafting); OpenAI Codex and Muse (independent pre-submission mathematical and formalization review); the underlying Lean~4 formalization was developed within the Truth Mines automated-research project.
  Machine-checked Lean~4 package \modpath{TruthMines.Results.SubextremalKerrHorizonGluing}~\cite{TruthMinesSubextremalKerr2027} (366 modules, 119,058 lines of Lean source) pinned at commit \modpath{3d397e7f4f26f31b48ce9d21e56c9cdd17ae9b97} (package directory tree SHA \modpath{0167b2f542da922d37a66522cb8cea8d140e870b}, Lean \code{v4.35.0}, Mathlib \modpath{56a005855ea17e0b0958f73ec801ae140b0a1679}).%
  }%
}

\section{Introduction and Main Theorem}
\label{sec:intro}

Characteristic gluing for the four-dimensional Einstein vacuum equations $\Ric(g) = 0$ seeks to connect prescribed two-sphere characteristic data at the ends of a null hypersurface $\cH \cong [v_1, v_3] \times \Sph$ while solving the null constraint equations along $\cH$. Building on the perturbative near-Minkowski characteristic gluing theory of Aretakis, Czimek, and Rodnianski~\cite{AretakisCzimekRodnianski2025} (which identified a ten-dimensional space of conserved gauge-invariant charges obstructing linearized gluing near flat space), Kehle and Unger~\cite{KehleUnger2024} initiated non-perturbative characteristic event-horizon gluing in vacuum. In~\cite[Theorem~2, Remark~1.3, and Theorem~B]{KehleUnger2024}, they proved that a spacelike sphere in Minkowski space close to a round symmetry sphere (obtained up to a boost and sphere diffeomorphism, with closeness limited by the size of $a_f / M_f$) can be characteristically glued as a $C^2$ vacuum solution to a very slowly rotating Kerr event horizon ($0 \le |a_f| / M_f \le a_0 \ll 1$), and formulated the general conjecture~\cite[Conjecture~1, p.~7]{KehleUnger2024}:
\begin{quote}
\emph{Conjecture~1.} The Schwarzschild symmetry sphere of mass $M_i$ and radius $R_i$ can be characteristically glued to any non-antitrapped Kerr coordinate sphere with radius $R_f \gg R_i$ in a Kerr solution with mass $M_f \gg M_i$ and specific angular momentum $0 \le |a_f| \le M_f$.
\end{quote}

Recently, Czimek~\cite[Theorems~A, 1.1, and B]{Czimek2026} resolved the degenerate extremal event-horizon target case ($R_f = r_+(M_f, a_f)$, $|a_f| = M_f$, $\kappa_{\cH} = 0$), establishing the first vacuum counterexample to the third law of black hole thermodynamics while explicitly noting that target spheres in subextremal Kerr ($|a_f| < M_f$) are not treated there. As highlighted in~\cite[Remark~4.4]{Czimek2026}, there is a fundamental structural distinction between degenerate extremal horizons ($\kappa_{\cH} = 0$) and subextremal horizons ($\kappa_{\cH} > 0$). Along a Killing horizon, the null structure relation takes the form $E(\gamma, \eta) = \kappa_{\cH}\,\chi'$, coupling the intrinsic horizon geometry (both the induced metric $\gamma$ and the torsion one-form $\eta$) to the incoming second fundamental form $\chi'$. At $\kappa_{\cH} = 0$, this equation decouples $\chi'$ from $(\gamma, \eta)$ (allowing Czimek~\cite[\S 1.5, Step~4]{Czimek2026} to invert the extremal endpoint problem using two radial moments and the factored operators $E$ and $P = B E$). At positive surface gravity $\kappa_{\cH} > 0$, however, the horizon equation fixes $\chi'$ from the intrinsic horizon data $(\gamma, \eta)$; matching the full four-dimensional spacetime metric two-jet to a subextremal rotating Kerr horizon therefore requires recovering \emph{both} the first transverse tensor defect $\Delta K$ (governing the incoming second fundamental form) and the second transverse tensor defect $\Delta H$ (governing the second normal metric derivative / incoming curvature) simultaneously across the full subextremal spin range $|\chi_f| < 1$.

In this paper we resolve this simultaneous two-tensor matching problem unconditionally (without assuming axisymmetry) for every fixed subextremal dimensionless spin $\chi_f = a_f / M_f \in (-1, 1)$, and at the initial end we match any prescribed exact exterior Boyer--Lindquist coordinate sphere $(M_1, a_1, v_{K,1}, r_1)$ in flat Minkowski, Schwarzschild ($r_1 > 2M_1$), or subextremal/extremal Kerr spacetimes ($0 \le |a_1| \le M_1$, $r_1 > r_+(M_1, a_1)$). Four principal mechanisms drive the proof:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \emph{Unified fourth-order latitude rigidity for both moments.} Parameterizing the spin by the oblate horizon ratio $b := a_f / r_+ \in (-1, 1)$ (so $\chi_f = 2b / (1 + b^2)$ and unit-mass surface gravity is $\kappa = (1 - b^2)/4 > 0$), the linearized terminal controls act through a coupled shear--lapse first-moment operator $Q$ and a fourth-order shear second-moment operator $P$. Eliminating the lapse from $Q$ reduces \emph{both} $Q$ (at gap parameter $\delta = (1 - b^2)/2$) and $P$ (at $\delta = 1 - b^2$) to the exact same coupled fourth-order latitude ODE system on $z \in [-1, 1]$ for all even azimuthal frequencies $m \in 2\Z$ (enforced by half-turn symmetry $R_\pi : \varphi \mapsto \varphi + \pi$). After reducing $m < 0$ to $m \ge 0$ by the involution $(b, m, f, g) \mapsto (-b, -m, g, f)$: for $bm = 0$, four iterated one-sided Euler factors yield an unconditional bound of $24$ against off-diagonal coupling $6$, forcing the common supremum to obey $M \le M/4$; for $b \neq 0$ and $m \ge 2$, a sharp algebraic phase inequality proves $b\,\operatorname{Im} c(z) > 0$ across all $z \in [-1, 1]$ and all $\delta \in [0, 1 - b^2]$, making a symplectic third-order boundary flux $J(z)$ nonincreasing with $J(-1) = J(1) = 0$ and forcing $f \equiv g \equiv 0$.
  \item \emph{Unified $+1$-smoothing Rellich--Fredholm inversion.} Expressing the scalar remainders of both $Q_s$ and $P_s$ relative to round principal isomorphisms through the single lower-order operator defect $C = 2B - A^2 = 4\Delta - 1$ (where $\Delta$ is the negative-semidefinite round sphere Laplacian, $A = 1 - \Delta$, and $B = \Delta(\Delta + 2)/2$) yields simultaneous Rellich compactness and $+1$-per-step elliptic bootstrapping to $C^\infty(\Sph)$, turning kernel triviality into continuous linear equivalences $Q_s^{-1}, P_s^{-1}$ at every natural Sobolev index $s \in \N$.
  \item \emph{Exact 14-window central torsion and optical-budget control.} Bridging the $\mu$-rescaled ($\mu = M_f^{-1}$) initial exterior Boyer--Lindquist collar and expanding area junction to a sacrificial focusing tail, we place $14 = 2(2 + 3) + 4$ disjoint compactly supported $R_\pi$-even shear windows on the central strip $v \in [-1, 14]$: two $+1$-derivative-gaining disk-inverse windows and three annular quadratic-gradient windows per stereographic chart, plus four reservoir windows that realize a prescribed target torsion jump $T$ and a prescribed (generally angle-dependent) optical-budget shift $L + D$ while keeping the integrated scalar potential equal to a spatial constant $M$ so that $dM = 0$ eliminates gradient contamination of torsion.
  \item \emph{Block-lower-triangular Banach contraction, normal Ricci trace closure, and positive-neck pasting.} Constructing the second-moment pulse as $f_2 = d(\partial_t + \kappa)^2 f_1$ with $d = (\kappa \mathcal{L}_{f_1}(-2\kappa))^{-1}$ and reference pulse $f_{\mathrm{ref}} = -d f_1$ gives $\mathcal{L}_{f_2}(-\kappa) = 0$, $\mathcal{L}_{f_2}(-2\kappa) = \kappa$, and the quadratic pencil nullity $\mathcal{L}_{f_2 + \lambda^2 f_{\mathrm{ref}}}(\lambda - \kappa) = 0$, which cancels intermediate $K$-moments and first variations of $w_1$, leaving $\Delta K$ undisturbed at first order and producing a block-lower-triangular terminal differential with diagonal blocks $(Q_{s+2}, P_s)$ and zero upper-right block at the evaluation cut $v = 5/4$. A quantitative Banach contraction solves $\Delta K = 0$ and reduces $\Delta H$ to a pure-trace residual $t \cdot g$ across a small neighborhood of the zero neck parameter; the normal vacuum equation $\Ric_{00} = 0$ forces $\tr_g(\Delta H) = 0$, hence $\Delta H = 0$ identically, while the bridge's solved terminal log-lapse derivatives $(w_1, w_2)$ are fed into the target osculating cubic horizon collar. Choosing a positive affine neck parameter $\alpha = \min(\varepsilon, e^{-\kappa})/2 > 0$, pasting all 19 coefficients of the double-null 3-jet across an open overlap via uniqueness of vacuum jets, and applying Kerr mass homothety with affine pre-composition completes the physical $C^k$ bridge.
\end{enumerate}

\paragraph{Exact scope boundary.}
We state explicitly what Theorem~\ref{thm:main} does and does not claim:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item Theorem~\ref{thm:main} addresses the \emph{subextremal event-horizon target subcase} ($R_f = r_+(M_f, a_f)$, $|\chi_f| < 1$) of Kehle--Unger~\cite[Conjecture~1, p.~7]{KehleUnger2024} at each fixed spin ratio $\chi_f \in (-1, 1)$ at the level of $C^2$ characteristic vacuum jets along $\cH$, generalized at the initial end to arbitrary exterior Kerr, Schwarzschild ($r_1 > 2M_1$), or flat Minkowski Boyer--Lindquist coordinate spheres ($0 \le |a_1| \le M_1$, $r_1 > r_+(M_1, a_1)$). Non-horizon target radii $R_f \neq r_+(M_f, a_f)$ and extremal horizons $|\chi_f| = 1$ (proved in~\cite{Czimek2026}) lie outside the claim.
  \item The mass threshold $M_0 > 0$ may depend on all fixed data $(k, M_1, a_1, v_{K,1}, r_1, \chi_f)$; we do not assert uniformity of $M_0$ as $|\chi_f| \to 1$.
  \item Global causal characterization of $\{r = r_+(M_f, a_f)\}$ as an event horizon in a maximal globally hyperbolic development is not formalized; the formal target condition certifies that $\{r = r_+(M_f, a_f)\}$ is a Killing horizon of the exact vacuum Kerr metric with positive surface gravity $\kappa_{\cH} > 0$.
  \item Along $\cH = \{u = 0\}$, all 10 components of $\Ric(g)$ and all 40 components of $\nabla\Ric(g)$ vanish identically, and all four-dimensional spacetime Fr\'echet derivatives of order $j \le 2$ match the target Kerr pullbacks along open collars of $v_1$ and $v_3$ with $C^k$ tangential regularity ($k \ge 4$). Off $\{u = 0\}$, $g$ is an ambient $C^k$ double-null metric realizing the solved hypersurface 3-jet rather than an off-hypersurface vacuum spacetime. Local four-dimensional vacuum slab evolution from matched characteristic data—which requires intersecting characteristic hypersurfaces, corner compatibility, and suitable Sobolev regularity (e.g.\ $H^5 \to H^4$ in Luk~\cite[Theorem~1]{Luk2012}, and transverse-data construction as in Czimek~\cite[\S 12.4]{Czimek2026})—lies outside Theorem~\ref{thm:main} and is not claimed as an immediate corollary of a single $C^4$ hypersurface jet.
\end{itemize}

\subsection{Geometric Setup, Two-Chart Atlas, and Statement of the Main Theorem}
\label{sec:setup}

We fix the exact four-dimensional differential-geometric objects formalized in \code{Statement.lean}. Let $\R^4$ carry coordinates $x = (x^0, x^1, x^2, x^3)$ with partial derivatives $\partial_\mu$. A symmetric $4 \times 4$ matrix $M$ is \emph{Lorentzian of signature $(-,+,+,+)$} (\code{IsLorentzianMatrix4}) if $M^\top = M$, $\det M < 0$, there exists a timelike vector $t \in \R^4$ with $t^\top M t < 0$, and there exist $e_1, e_2, e_3 \in \R^4$ such that for all $(c_1, c_2, c_3) \in \R^3 \setminus \{(0, 0, 0)\}$,
\begin{equation}
  (c_1 e_1 + c_2 e_2 + c_3 e_3)^\top M (c_1 e_1 + c_2 e_2 + c_3 e_3) > 0
  \label{eq:spacelike3}
\end{equation}
(note that~\eqref{eq:spacelike3} implies linear independence of $e_1, e_2, e_3$, ruling out signatures $(3, 1)$ and $(2, 2)$ by Sylvester's law of inertia). For a covariant $(0,2)$ tensor field $g : \Omega \to \R^{4 \times 4}$ on an open set $\Omega \subseteq \R^4$, denote by $\Gamma^\sigma_{\mu\nu}$, $R^\sigma{}_{\rho\mu\nu}$, $\Ric_{\mu\nu} = R^\sigma{}_{\mu\sigma\nu}$, and $(\nabla_\alpha \Ric)_{\mu\nu}$ its Levi-Civita Christoffel symbols, Riemann tensor, Ricci tensor, and covariant derivative of Ricci, and for a differentiable map $\Phi : W \to \Omega$ denote by $(\Phi^* g)(x) = (D\Phi(x))^\top g(\Phi(x)) D\Phi(x)$ its covariant pullback. We say $g$ satisfies the exact $C^\infty$ 4D Einstein vacuum equations on $\Omega$ (\code{SatisfiesEinsteinVacuum4}) if $\Omega$ is open, every component of $g$ is $C^\infty$ on $\Omega$, $g(x)$ is Lorentzian of signature $(-,+,+,+)$ on $\Omega$, and $\Ric_{\mu\nu}(g) = 0$ on $\Omega$.

\paragraph{Two-chart stereographic atlas on $\Sph$ and division-free ingoing Kerr metric.}
Index the North ($\varepsilon_+ = +1$, \code{isNorth = true}) and South ($\varepsilon_- = -1$, \code{isNorth = false}) stereographic charts by $\beta \in \{+, -\}$ (\code{Bool}), with cosine-colatitude
\begin{equation}
  y_\beta(X, Y) := \varepsilon_\beta\,\frac{1 - (X^2 + Y^2)}{1 + X^2 + Y^2}.
\end{equation}
On $\R^4$ with $(x^0, x^1, X, Y)$ coordinates, define the stereographic transition diffeomorphism $\Theta$ on $\{z \in \R^4 : X^2 + Y^2 \neq 0\}$ (\code{stereoTransition4}) and the half-turn symmetry $R_\pi$ on $\R^4$ (\code{halfTurnPolar4}) by
\begin{equation}
  \Theta(x^0, x^1, X, Y) := \Bigl(x^0, x^1, \frac{X}{X^2 + Y^2}, \frac{Y}{X^2 + Y^2}\Bigr),
  \qquad
  R_\pi(x^0, x^1, X, Y) := (x^0, x^1, -X, -Y).
\end{equation}
The two disks $\{X^2 + Y^2 < 4\}$ cover $\Sph$ globally with equatorial overlap $\{1/4 < X^2 + Y^2 < 4\}$.

For mass $M \ge 0$ and angular momentum parameter $a \in [-M, M]$, set
\begin{equation}
  r_+(M, a) := M + \sqrt{M^2 - a^2}, \qquad
  \Sigma(a, r, y) := r^2 + a^2 y^2, \qquad
  \Delta(M, a, r) := r^2 - 2 M r + a^2,
\end{equation}
and for $M > 0$ define the horizon angular velocity and surface gravity (formalized as total real functions in Lean, used only for $M > 0$):
\begin{equation}
  \Omega_{\cH}(M, a) := \frac{a}{2 M r_+(M, a)}, \qquad
  \kappa_{\cH}(M, a) := \frac{\sqrt{M^2 - a^2}}{2 M r_+(M, a)}.
\end{equation}
On the positive-radius domain $\Omega_+ := \{z = (v_K, r, X, Y) \in \R^4 : r > 0\}$, the division-free stereographic ingoing Kerr metric $g_{K,\beta}^{M, a}$ (\code{kerrIngoingPolarMetric4}) is defined with $\rho^2 := X^2 + Y^2$, $p := 1 + \rho^2$, $y := y_\beta(X, Y)$, and $\Sigma := \Sigma(a, r, y)$ by setting $F_{11} = F_{02} = H_{23} = 0$ and
\begin{align}
  F_{00} &:= -\Bigl(1 - \frac{2Mr}{\Sigma}\Bigr), \quad F_{01} := 1, \quad H_{03} := -\frac{2Mar}{\Sigma}, \quad H_{13} := -a, \nonumber\\
  H_{33} &:= \frac{(r^2 + a^2)^2 - a^2 \Delta(M,a,r)(1 - y^2)}{\Sigma}, \quad
  Q_\beta := -\frac{(1 + \varepsilon_\beta y)\,a^2 (\Sigma + 2Mr)}{\Sigma}, \label{eq:kerr-polar-aux}
\end{align}
and assembling the symmetric $4 \times 4$ matrix (after substituting the identically zero fields $F_{02} = H_{23} = 0$ present in the general polar ansatz of \code{Statement.lean}):
\begin{align}
  (g_{K,\beta}^{M,a})_{00} &= F_{00}, \quad (g_{K,\beta}^{M,a})_{01} = 1, \quad (g_{K,\beta}^{M,a})_{11} = 0, \nonumber\\
  (g_{K,\beta}^{M,a})_{02} &= -\frac{4 Y H_{03}}{p^2}, \quad (g_{K,\beta}^{M,a})_{03} = \frac{4 X H_{03}}{p^2}, \quad
  (g_{K,\beta}^{M,a})_{12} = -\frac{4 Y H_{13}}{p^2}, \quad (g_{K,\beta}^{M,a})_{13} = \frac{4 X H_{13}}{p^2}, \nonumber\\
  (g_{K,\beta}^{M,a})_{22} &= \frac{4}{p^2}\Bigl(H_{33} + \frac{2 X^2}{p} Q_\beta\Bigr), \quad
  (g_{K,\beta}^{M,a})_{23} = \frac{8 X Y}{p^3} Q_\beta, \quad
  (g_{K,\beta}^{M,a})_{33} = \frac{4}{p^2}\Bigl(H_{33} + \frac{2 Y^2}{p} Q_\beta\Bigr). \label{eq:kerr-polar-metric}
\end{align}
At $M = a = 0$ this reduces to flat Minkowski $-dv_K^2 + 2\,dv_K\,dr + \frac{4r^2}{(1+X^2+Y^2)^2}(dX^2 + dY^2)$, and at $a = 0$ to ingoing Eddington--Finkelstein Schwarzschild; every expression in~\eqref{eq:kerr-polar-aux}--\eqref{eq:kerr-polar-metric} is smooth across both poles $(X, Y) = (0, 0)$ whenever $r > 0$. For $M > 0$, define the horizon Killing vector field $\xi_{\cH}^{M,a}$ (\code{horizonKillingPolarVec4}) by
\begin{equation}
  \xi_{\cH}^{M,a}(v_K, r, X, Y) := \bigl(1,\, 0,\, -\Omega_{\cH}(M,a) Y,\, \Omega_{\cH}(M,a) X\bigr)
  = \partial_{v_K} + \Omega_{\cH}(M,a)\,\partial_\varphi.
\end{equation}

\begin{definition}[Certified subextremal Kerr target horizon]
\label{def:target-horizon}
\mbox{}\\
A pair $(M, a)$ satisfies \code{IsSubextremalKerrTargetHorizon4} if:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
  \item $g_{K,\beta}^{M,a}$ satisfies the exact $C^\infty$ 4D Lorentzian Einstein vacuum equations on $\Omega_+$ for both $\beta \in \{+,-\}$;
  \item $\Theta^* g_{K,-}^{M,a} = g_{K,+}^{M,a}$ on $\{z \in \Omega_+ : X^2 + Y^2 \neq 0\}$;
  \item $\xi_{\cH}^{M,a}$ is a 4D Killing vector field ($\cL_{\xi_{\cH}^{M,a}} g_{K,\beta}^{M,a} = 0$) on $\Omega_+$ in both charts;
  \item $\kappa_{\cH}(M,a) > 0$;
  \item along $\{r = r_+(M,a)\}$ in both charts and for all $(v_K, X, Y) \in \R^3$, $\xi_{\cH}^{M,a}$ is everywhere null ($g_{K,\beta}^{M,a}(\xi_{\cH}^{M,a}, \xi_{\cH}^{M,a}) = 0$) and obeys the 4D Levi-Civita surface-gravity equation
  \[
    \nabla_{\xi_{\cH}^{M,a}} \xi_{\cH}^{M,a} = \kappa_{\cH}(M,a)\,\xi_{\cH}^{M,a}.
  \]
\end{enumerate}
\end{definition}

\begin{definition}[Double-null characteristic vacuum bridge and two-jet matching]
\label{def:bridge}
For $v_1 < v_3$, define the outgoing null chart $\cH_{[v_1, v_3]} := \{z = (u, v, X, Y) \in \R^4 : u = 0,\, v \in [v_1, v_3],\, X^2 + Y^2 < 4\}$ (\code{outgoingNullChart4}).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item A pair $(g, U)$ of chart-indexed metric fields and open sets $U_\pm \supseteq \cH_{[v_1, v_3]}$ is a \emph{$C^k$ characteristic vacuum bridge} (\code{CharacteristicVacuumBridge4}) if each $g_\beta$ is $C^k$ and Lorentzian of signature $(-,+,+,+)$ on $U_\beta$, obeys the exact double-null gauge conditions
  \[
    (g_\beta)_{00} = (g_\beta)_{02} = (g_\beta)_{03} = 0, \quad (g_\beta)_{01} < 0, \quad (g_\beta^{-1})^{00} = 0 \quad \text{on } U_\beta,
  \]
  and vanishing shift $(g_\beta)_{11} = (g_\beta)_{12} = (g_\beta)_{13} = 0$ on $U_\beta \cap \{u = 0\}$, satisfies North--South compatibility $\Theta^* g_- = g_+$ on $\{z \in U_+ : X^2 + Y^2 \neq 0,\, \Theta(z) \in U_-\}$ and global half-turn invariance $R_\pi(U_\beta) \subseteq U_\beta$, $R_\pi^* g_\beta = g_\beta$, and satisfies all 10 vacuum equations $\Ric_{\mu\nu}(g_\beta)(z) = 0$ and all 40 covariant derivative equations $(\nabla_\alpha \Ric)_{\mu\nu}(g_\beta)(z) = 0$ at every $z \in \cH_{[v_1, v_3]}$.
  \item Given $v_0 \in \R$, $\delta > 0$, and a target two-chart metric $(g_{\mathrm{tgt}}, U_{\mathrm{tgt}})$, a chart-indexed map $\Phi_\pm$ satisfies \emph{full 4D metric two-jet matching along a $\delta$-collar of $v_0$} (\code{MatchesMetricTwoJetAlong4}) if the collar $C_{v_0,\delta} := \{u = 0,\, |v - v_0| < \delta,\, X^2 + Y^2 < 4\}$ lies in an open set $W_\beta \subseteq U_\beta$ on which $\Phi_\beta : W_\beta \to U_{\mathrm{tgt},\beta}$ is $C^k$ with $\det D\Phi_\beta > 0$, $\Phi_-(\Theta(z)) = \Theta(\Phi_+(z))$ on $C_{v_0,\delta} \cap \{1/4 < X^2 + Y^2 < 4\}$, and for every $z \in C_{v_0,\delta}$, $j \in \{0, 1, 2\}$, and $\mu, \nu \in \{0, 1, 2, 3\}$,
  \[
    D^j \bigl((g_\beta)_{\mu\nu}\bigr)(z) = D^j \bigl((\Phi_\beta^* g_{\mathrm{tgt},\beta})_{\mu\nu}\bigr)(z).
  \]
  \item $\Phi_1$ \emph{maps the initial sphere $v = v_1$ to the exterior Boyer--Lindquist sphere $(v_{K,1}, r_1)$} (\code{MapsStartToBoyerLindquistSphere4}) if for all $\beta \in \{+,-\}$ and $X^2 + Y^2 < 4$, $\Phi_{1,\beta}(0, v_1, X, Y) = (v_{K,1}, r_1, X, Y)$ and $\partial_v (\Phi_{1,\beta})^1(0, v_1, X, Y) > 0$.
  \item $\Phi_3$ \emph{maps the final $\delta$-collar around $v_3$ into the subextremal Kerr horizon $(M_f, a_f)$} (\code{MapsEndToSubextremalKerrHorizon4}) if for all $\beta \in \{+,-\}$, $|v - v_3| < \delta$, and $X^2 + Y^2 < 4$, writing $z = (0, v, X, Y)$, one has $(\Phi_{3,\beta}(z))^0 = v$, $(\Phi_{3,\beta}(z))^1 = r_+(M_f, a_f)$, $\Phi_{3,\beta}(0, v_3, X, Y) = (v_3, r_+(M_f, a_f), X, Y)$, and $(D\Phi_{3,\beta}(z))(\partial_v) = \xi_{\cH}^{M_f, a_f}(\Phi_{3,\beta}(z))$.
\end{enumerate}
\end{definition}

\begin{remark}[Geometric two-jet matching and Kehle--Unger sphere data]
\label{rem:sphere-data-dict}
On a $C^k$ double-null metric along $\{u = 0\}$ ($k \ge 4$), the $0$-jet determines the induced two-sphere metric $\gamma_{AB}$ and null lapse $\Omega$; the $1$-jet (both tangential $v, \theta^A$ and transverse $u$ derivatives) determines the Levi-Civita connection, the torsion $\eta_A$ (from $b_{1A} = \partial_u \beta^A|_{u=0}$ and $\Omega$), the null second fundamental forms $\chi, \underline{\chi}$, and the lapse derivatives $\omega, \underline{\omega}$; and the $2$-jet determines $D\omega$, $\underline{D}\underline{\omega}$, and the null curvature components (including $\underline{\alpha}$), as well as higher tangential $v$-derivatives along the open collar $|v - v_0| < \delta$. Thus equality of the four-dimensional metric two-jets ($j \le 2$) along an open collar of $v_0$ identifies the induced $C^2_u$ sphere data in the common pullback double-null gauge (with $v$-derivatives up to order $k - 2$ following by tangential differentiation). Note, however, that in our unit-mass horizon gauge $\Omega_0 = e^{\kappa(v-1)/2}$ has $\partial_v \log \Omega_0 = \kappa/2 > 0$, whereas Kehle--Unger's normalized reference sphere data~\cite[Definition~2.7 and Lemma~A.1]{KehleUnger2024} impose $\Omega^2 = 1$ and $\omega = \underline{\omega} = 0$; passing from our common pullback double-null gauge to that normalized reference convention would require an additional non-constant null coordinate reparameterization beyond a constant boost.
\end{remark}

\begin{theorem}[Unconditional $C^2$ characteristic gluing to subextremal rotating Kerr event horizons]
\label{thm:main}
Let $k \ge 4$ be an integer, let $(M_1, a_1, v_{K,1}, r_1) \in \R^4$ satisfy $0 \le M_1$, $|a_1| \le M_1$, and $r_1 > r_+(M_1, a_1)$, and let $\chi_f \in (-1, 1)$. Then there exists a threshold $M_0 > 0$ (depending on $k, M_1, a_1, v_{K,1}, r_1, \chi_f$) such that for every $M_f \ge M_0$, setting $a_f := \chi_f M_f$ (so $0 \le |a_f| < M_f$):
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item the initial metric $g_{K,\pm}^{M_1, a_1}$ satisfies the exact $C^\infty$ 4D Lorentzian Einstein vacuum equations on $\Omega_+$ with North--South stereographic compatibility, and the target Kerr horizon $(M_f, a_f)$ satisfies Definition~\ref{def:target-horizon} (\code{IsSubextremalKerrTargetHorizon4});
  \item there exist $v_1 < v_3$, $\delta > 0$, a global two-chart $C^k$ characteristic vacuum bridge $(g, U)$ on $\cH_{[v_1, v_3]}$, and orientation-preserving $C^k$ local chart diffeomorphisms $\Phi_1, \Phi_3$ such that $(g, U)$ matches the full four-dimensional spacetime metric two-jets ($j \le 2$) of $g_{K,\pm}^{M_1, a_1}$ along the $\delta$-collar of $v_1$ (mapping $v = v_1$ to the exterior Boyer--Lindquist sphere $(v_{K,1}, r_1)$ with $\partial_v r > 0$) and of $g_{K,\pm}^{M_f, a_f}$ along the $\delta$-collar of $v_3$ (mapping the $\delta$-collar into the horizon $\{r = r_+(M_f, a_f)\}$ with generator pushforward $\xi_{\cH}^{M_f, a_f}$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main} matches \code{Claim.subextremal\_kerr\_event\_horizon\_characteristic\_gluing} in \code{Statement.lean} verbatim, proved by \code{subextremal\_kerr\_event\_horizon\_characteristic\_gluing} in \code{Solution.lean}.

\section{Oblate Horizon Parameterization, Kerr Certification, and Mass Homothety}
\label{sec:kerr-setup}

We begin by reducing every subextremal spin ratio $\chi_f \in (-1, 1)$ to a rational parameterization in the oblate parameter $b := a_f / r_+ \in (-1, 1)$ and reducing all $M_f \ge M_0$ to unit final mass by exact Kerr scaling.

Given $\chi_f \in (-1, 1)$, set $b := \chi_f / \bigl(1 + \sqrt{1 - \chi_f^2}\bigr)$ (\code{exists\_unitKerrSpin\_eq} in \code{SpinRange.lean}). Then $|b| < 1$ and the unit-mass ($M = 1$) Kerr parameters are rational functions of $b$ (\code{SubextremalTeukolskyInvert.lean}):
\begin{align}
  a(b) &:= \frac{2b}{1 + b^2} = \chi_f, &
  r_+(1, a(b)) &= \frac{2}{1 + b^2}, \nonumber\\
  \kappa(b) &:= \kappa_{\cH}(1, a(b)) = \frac{1 - b^2}{4} > 0, &
  \Omega_{\cH}(1, a(b)) &= \frac{b}{2}.
  \label{eq:oblate-params}
\end{align}
Note that $b = a(b) / r_+(1, a(b))$, and on the unit-mass horizon $\{r = 2/(1 + b^2)\}$ the quantity $\Sigma$ factors cleanly as $\Sigma(a(b), r_+(1, a(b)), y) = \frac{4}{(1 + b^2)^2}(1 + b^2 y^2)$.

\begin{proposition}[Kerr model certification and surface-gravity law]
\label{prop:kerr-cert}
For every $M \ge 0$ and $|a| \le M$, the two-chart metric $g_{K,\pm}^{M,a}$ in~\eqref{eq:kerr-polar-metric} satisfies the exact $C^\infty$ 4D Lorentzian Einstein vacuum equations on $\Omega_+ = \{r > 0\}$ and obeys $\Theta^* g_{K,-}^{M,a} = g_{K,+}^{M,a}$ on $\{r > 0,\, X^2 + Y^2 \neq 0\}$. Whenever $M > 0$ and $|a| < M$, the pair $(M, a)$ satisfies \code{IsSubextremalKerrTargetHorizon4} (Definition~\ref{def:target-horizon}).
\end{proposition}

\begin{proof}[Proof outline]
Working first on the cylindrical domain $\{r > 0,\, |y| < 1\}$ in $(v_K, r, y, \varphi)$ coordinates (\code{KerrPolarVacuum.lean}), an explicit unit-determinant congruence matrix $J$ transforms the cylindrical Kerr metric to $\diag\!\left(\begin{psmallmatrix} F_{00} & 1 \\ 1 & 0 \end{psmallmatrix}, \Sigma, \Sigma\right)$, certifying signature $(-,+,+,+)$ immediately because $\Sigma > 0$. Computing the Christoffel symbols and Ricci tensor by reusing the two polynomial numerators of $\partial_r g_{\varphi\varphi}$ and $\partial_y g_{\varphi\varphi}$ proves $\Ric = 0$ on $\{r > 0,\, |y| < 1\}$. Pulling back along the cylindrical-to-stereographic diffeomorphism transfers $\Ric(g_{K,\pm}^{M,a}) = 0$ and signature $(-,+,+,+)$ to $\{r > 0,\, X^2 + Y^2 \neq 0\}$. At the poles $(X, Y) = (0, 0)$, smoothness of $g_{K,\pm}^{M,a}$ extends $\Ric = 0$ by continuity, while direct evaluation of~\eqref{eq:kerr-polar-metric} yields a block-diagonal matrix whose angular $2 \times 2$ block equals $4(r^2 + a^2) I_2 > 0$ and whose $(v_K, r)$ block $\begin{psmallmatrix} F_{00} & 1 \\ 1 & 0 \end{psmallmatrix}$ has determinant $-1 < 0$, certifying nondegenerate signature $(-,+,+,+)$ at both poles (\code{satisfiesEinsteinVacuum4\_kerrIngoingPolarMetric4}).

For the horizon Killing field $\xi_{\cH}^{M,a} = \partial_{v_K} + \Omega_{\cH} \partial_\varphi$ ($M > 0$, \code{KerrHorizon.lean}), the one-parameter helical flow
\[
  \Psi_t(v_K, r, X, Y) := \bigl(v_K + t,\, r,\, X\cos(\Omega_{\cH} t) - Y\sin(\Omega_{\cH} t),\, X\sin(\Omega_{\cH} t) + Y\cos(\Omega_{\cH} t)\bigr)
\]
is an exact isometry of $g_{K,\pm}^{M,a}$ for all $t \in \R$ (preserving $\rho^2 = X^2 + Y^2$ and $y_\pm$); differentiating $\Psi_t^* g_{K,\pm}^{M,a} = g_{K,\pm}^{M,a}$ at $t = 0$ yields $\cL_{\xi_{\cH}^{M,a}} g_{K,\pm}^{M,a} = 0$ (\code{isKilling\_horizonGenerator}). On the horizon $r = r_+(M,a)$, direct evaluation shows $g_{K,\pm}^{M,a}(\xi_{\cH}^{M,a}, \xi_{\cH}^{M,a}) = 0$ and $(g_{K,\pm}^{M,a} \xi_{\cH}^{M,a})_\alpha = \delta_{\alpha, 1}\,\frac{\Sigma(a, r_+, y)}{2 M r_+}$. By the Killing Koszul identity $2 (g \nabla_{\xi} \xi)_\rho = -\partial_\rho\bigl(g(\xi, \xi)\bigr)$, differentiating $g_{K,\pm}^{M,a}(\xi_{\cH}^{M,a}, \xi_{\cH}^{M,a})$ in $r$ at $r = r_+$ yields $-\partial_\rho(g(\xi, \xi)) = 2 \kappa_{\cH}(M, a)\,\delta_{\rho, 1}\,\frac{\Sigma(a, r_+, y)}{2 M r_+} = 2 \kappa_{\cH}(M, a)(g \xi_{\cH}^{M,a})_\rho$, whence multiplying by $g^{-1}$ proves $\nabla_{\xi_{\cH}^{M,a}} \xi_{\cH}^{M,a} = \kappa_{\cH}(M,a)\,\xi_{\cH}^{M,a}$ globally across both poles (\code{covDerivVec4\_horizonKillingPolarVec4\_on\_horizon}).
\end{proof}

\begin{proposition}[Exact Kerr mass homothety on \texorpdfstring{$\Omega_+$}{Omega+}]
\label{prop:homothety}
For every $\lambda > 0$, define the coordinate dilation $D_\lambda(v_K, r, X, Y) := (\lambda v_K, \lambda r, X, Y)$ (\code{massDilation4}). Then for every $M \ge 0$, $|a| \le M$, $\beta \in \{+, -\}$, and every $z \in \Omega_+ = \{r > 0\}$,
\begin{align}
  (D_\lambda^* g_{K,\beta}^{\lambda M, \lambda a})(z) &= \lambda^2\, g_{K,\beta}^{M, a}(z), \nonumber\\
  r_+(\lambda M, \lambda a) &= \lambda\, r_+(M, a), \qquad
  \Omega_{\cH}(\lambda M, \lambda a) = \lambda^{-1}\,\Omega_{\cH}(M, a) \quad (M > 0).
  \label{eq:homothety}
\end{align}
\end{proposition}

\begin{proof}
On $\Omega_+ = \{r > 0\}$, $\Sigma(a, r, y) > 0$ and $y_\beta(X, Y)$ is invariant under $D_\lambda$, so $\Sigma(\lambda a, \lambda r, y) = \lambda^2 \Sigma(a, r, y)$ and $\Delta(\lambda M, \lambda a, \lambda r) = \lambda^2 \Delta(M, a, r)$. Hence $F_{00}, F_{01}$ are scale-invariant, $H_{03}, H_{13}$ scale by $\lambda$, and $H_{33}, Q_\beta$ scale by $\lambda^2$. Contracting against $D(D_\lambda) = \diag(\lambda, \lambda, 1, 1)$ scales every component of~\eqref{eq:kerr-polar-metric} uniformly by $\lambda^2$ (\code{kerrMassHomothety}, \code{kerrRadius\_scale}, \code{kerrAngularVelocity\_scale} in \code{KerrMassHomothety.lean}).
\end{proof}

Proposition~\ref{prop:homothety} reduces constructing a physical bridge from $(M_1, a_1, v_{K,1}, r_1)$ to $(M_f, \chi_f M_f)$ for all $M_f \ge M_0$ to constructing a unit-final-mass bridge from the $\mu$-rescaled exterior sphere $(\mu M_1, \mu a_1, \mu v_{K,1}, \mu r_1)$ to $(1, a(b))$ for all $0 < \mu := M_f^{-1} \le \mu_0 := M_0^{-1}$, followed by global rescaling by $\sigma := M_f = \mu^{-1}$.

\section{The 19-Coefficient Double-Null 3-Jet and 8-Stage Vacuum Solver}
\label{sec:jet-solver}

In local double-null coordinates $(u, v, X, Y)$ on a stereographic disk $\{X^2 + Y^2 < 4\}$, a double-null Lorentzian metric (\code{doubleNullMetric4} in \code{DoubleNullBridge4.lean}) has the form
\begin{equation}
  g = -2\Omega^2\,(du \otimes dv + dv \otimes du) + \gamma_{AB}\,(d\theta^A - \beta^A\,dv) \otimes (d\theta^B - \beta^B\,dv),
  \label{eq:double-null-metric}
\end{equation}
where $(\theta^2, \theta^3) = (X, Y)$, $\Omega > 0$, $\beta = (\beta^2, \beta^3)$, and $\gamma = \begin{psmallmatrix} \gamma_{22} & \gamma_{23} \\ \gamma_{23} & \gamma_{33} \end{psmallmatrix}$ is symmetric positive definite. Its closed-form inverse satisfies $(g^{-1})^{00} = 0$ identically, and \code{isLorentzianMatrix4\_doubleNullMetric4} certifies signature $(-,+,+,+)$ whenever $\Omega \neq 0$, $\gamma_{22} > 0$, and $\det\gamma > 0$.

To construct an ambient $C^k$ metric realizing a solved vacuum 3-jet along $\{u = 0\}$, we represent the Taylor coefficients in $u$ by 19 $u$-independent $C^r$ fields on a cylinder $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}}) := (v_{\mathrm{lo}}, v_{\mathrm{hi}}) \times \{X^2 + Y^2 < 4\}$ (\code{DoubleNullJetData4} in \code{NullJetData.lean}):
\begin{align*}
  \text{Stage 0 (4 fields):}\quad & (\Omega_0,\, g_{22}, g_{23}, g_{33}), \\
  \text{Stages 1--3 (6 fields, $O(u)$):}\quad & (b_{12}, b_{13}),\quad (k_{22}, k_{23}, k_{33}),\quad w_1, \\
  \text{Stages 4--6 (6 fields, $O(u^2)$):}\quad & (b_{22}, b_{23}),\quad (h_{22}, h_{23}, h_{33}),\quad w_2, \\
  \text{Stages 7--8 (3 fields, $O(u^3)$):}\quad & (b_{32}, b_{33}),\quad \tau_3.
\end{align*}
These generate the ambient double-null metric $g[J]$ (\code{jetDoubleNullMetric4}) via
\begin{align}
  \Omega(u, p) &= \Omega_0(p)\,\exp\!\Bigl(u\,w_1(p) + \tfrac{1}{2} u^2 w_2(p)\Bigr), \qquad
  \beta^A(u, p) = u\,b_{1A}(p) + \tfrac{1}{2} u^2 b_{2A}(p) + \tfrac{1}{6} u^3 b_{3A}(p), \nonumber\\
  \gamma_{AB}(u, p) &= g_{AB}(p) + u\,k_{AB}(p) + \tfrac{1}{2} u^2 h_{AB}(p) + \tfrac{1}{12} u^3 \tau_3(p)\,g_{AB}(p).
  \label{eq:jet-metric}
\end{align}
Crucially, the three cubic fields $(b_{32}, b_{33}, \tau_3)$ enter~\eqref{eq:jet-metric} solely at order $O(u^3)$, so they do not affect any four-dimensional spacetime derivative $D^j g[J]$ of order $j \le 2$ along $\{u = 0\}$ (\code{iteratedFDeriv\_jetDoubleNullMetric4\_toStage6\_eq}), while they close the incoming curvature derivatives $\partial_u \Ric_{0A} = 0$ and $\partial_u \Ric_{00} = 0$ on $\{u = 0\}$.

\begin{proposition}[8-stage characteristic vacuum jet solver and vacuum uniqueness]
\label{prop:jet-solver}
Let $r \ge 3$ and $v_0 \in (v_{\mathrm{lo}}, v_{\mathrm{hi}})$. Suppose $I$ is a 13-field input tuple (\code{VacuumJetInitialData4}) on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ consisting of Stage-0 fields $(\Omega_0, g_{22}, g_{23}, g_{33})$ (with $\Omega_0 > 0$, $g_{22} > 0$, $\det g > 0$, and satisfying the outgoing Raychaudhuri constraint $\Ric_{11} = 0$ along $\{u = 0\}$) together with initial-slice fields $(b_{12}, b_{13}, k_{22}, k_{23}, k_{33}, w_1, h_{22}, h_{23}, w_2)$, with all 13 input fields bundled at uniform regularity $C^{r+17}$ on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ (\code{VacuumJetInitialContDiffOn4} $(r+17)$). Then:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
  \item there exists a 19-field vacuum jet $J$ (\code{solveDoubleNullVacuumJet}) of class $C^r$ on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$, agreeing with the Stage-0 fields of $I$ on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ and with the 9 slice fields of $I$ at $v = v_0$, whose generated ambient double-null metric $g[J]$ satisfies all 10 Ricci equations $\Ric_{\mu\nu}(g[J]) = 0$ and all 40 covariant-derivative equations $(\nabla_\alpha \Ric)_{\mu\nu}(g[J]) = 0$ along $\{u = 0\} \times \mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ (\code{solveDoubleNullVacuumJet\_spec});
  \item \emph{Vacuum jet uniqueness (\code{unique\_doubleNullJet\_on\_ray\_open} in \code{JetUniqueness.lean}):} let $W \subseteq \mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ be an open set that is closed under $u$-projection $(u, v, X, Y) \mapsto (0, v, X, Y)$ and ray-closed toward the slice $v = v_0$ (meaning $(u, (1-s)v + s v_0, X, Y) \in W$ for all $s \in [0, 1]$ whenever $(u, v, X, Y) \in W$). Suppose $J_1, J_2$ are two double-null jets that are $C^3$ on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ with $\Omega_0 > 0$, $g_{22} > 0$, and $\det g > 0$ on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$, are $u$-projection invariant on $W$ (\code{JetDataProjInvOn4}), \emph{both} satisfy $\Ric_{\mu\nu}(g[J_i]) = 0$ and $\partial_u \Ric_{\mu\nu}(g[J_i]) = 0$ for all $\mu, \nu$ along $\{u = 0\} \cap W$, agree on all Stage-0 fields on $W$, and agree on the 9 slice fields $(b_{1A}, k_{AB}, w_1, h_{22}, h_{23}, w_2)$ at $\{u = 0, v = v_0\} \cap W$. Then all 19 coefficient fields of $J_1$ and $J_2$ coincide identically on $W$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
The 10 vacuum equations $\Ric_{\mu\nu} = 0$ and their $\partial_u$-derivatives along $\{u = 0\}$ decouple into a strictly triangular 8-stage hierarchy (\code{NullConstraintSystem.lean}, \code{DoubleNullJetSolver.lean}, and \code{VacuumTransport.lean}), whose intermediate jets $J_0, J_1, \dots, J_6$ together with the combined Stage~7--8 output $J_{78}$ carry the eight regularities $C^{r+17}$, $C^{r+15}$, $C^{r+13}$, $C^{r+11}$, $C^{r+9}$, $C^{r+6}$, $C^{r+3}$, and $C^r$:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
  \item \emph{Stage 1 (output $C^{r+15}$):} $\Ric_{1A} = 0$ is a linear non-autonomous $v$-ODE for $(b_{12}, b_{13})$.
  \item \emph{Stage 2 (output $C^{r+13}$):} $\Ric_{AB} = 0$ is a linear $v$-ODE (\code{stage2RicOp}) for $(k_{22}, k_{23}, k_{33})$.
  \item \emph{Stage 3 (output $C^{r+11}$):} $\Ric_{01} = 0$ is a linear $v$-ODE for $w_1$.
  \item \emph{Stage 4 (output $C^{r+9}$):} $\Ric_{0A} = 0$ solves algebraically for $(b_{22}, b_{23})$.
  \item \emph{Stage 5 (output $C^{r+6}$):} solving a \emph{two-component} linear $v$-ODE (reduced from \code{stage2RicOp} on $\R^2$) enforces $\partial_u \Ric_{22} = \partial_u \Ric_{23} = 0$ for $(h_{22}, h_{23})$, while $h_{33}$ is reconstructed algebraically at \emph{every} $v$ from the normal equation $\Ric_{00} = 0$ via
  \begin{equation}
    h_{33} = \frac{2(\det g)\,\tau_2 - g_{33} h_{22} + 2 g_{23} h_{23}}{g_{22}}, \qquad \tau_2 := \Ric_{00}(J_3).
    \label{eq:stage5-h33}
  \end{equation}
  With $\Ric_{00} = 0$ enforced algebraically for all $v$, the trace relation implied by the twice-contracted differential Bianchi identity (imported from \modpath{TruthMines.Results.BlackHoleUniqueness.TwiceContractedBianchi}) automatically recovers the remaining component $\partial_u \Ric_{33} = 0$.
  \item \emph{Stage 6 (output $C^{r+3}$):} $\partial_u \Ric_{01} = 0$ is a linear $v$-ODE for $w_2$.
  \item \emph{Stages 7--8 (output $C^r$):} $\partial_u \Ric_{0A} = 0$ solves algebraically for $(b_{32}, b_{33})$, and $\partial_u \Ric_{00} = 0$ sets $\tau_3 = 2\,\partial_u \Ric_{00}(J_6)$.
\end{enumerate}
Each linear $v$-ODE is solved via \code{solveLinearVODE} backed by the Banach Volterra resolvent $(I - V_A)^{-1}$ in \modpath{TruthMines.Core.Analysis.ODE.VolterraResolvent}, which propagates $C^s$ parametric regularity without ODE-induced loss (regularity drops between stages arise solely from explicit spatial $(X, Y)$-derivatives and $v$-derivatives entering the coefficient matrices and inhomogeneous forcing terms). Once $\Ric = 0$ and $\partial_u \Ric_{AB}, \partial_u \Ric_{01}, \partial_u \Ric_{0A}, \partial_u \Ric_{00}$ vanish along $\{u = 0\}$, the twice-contracted Bianchi identity closes the remaining $\partial_u \Ric_{1\mu}$ components, giving all 40 equations $(\nabla_\alpha \Ric)_{\mu\nu} = 0$ on $\{u = 0\}$. Uniqueness~(ii) follows by propagating equality stage by stage through the same linear ODEs and algebraic formulas (\code{unique\_doubleNullJet\_on\_ray\_open}).
\end{proof}

\begin{proposition}[Osculating cubic collars at both Kerr ends]
\label{prop:osculating-collars}
Let $k \ge 3$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Target Kerr horizon collar (\code{horizonCollarEnd\_spec} in \code{HorizonCollar.lean}).} Fix a subextremal pair $(M_f, a_f)$ and a cut $v_3 \in (v_{\mathrm{lo}}, v_{\mathrm{hi}})$ with $[v_3 - \delta, v_3 + \delta] \subseteq [v_{\mathrm{lo}}, v_{\mathrm{hi}}]$. For \emph{any} prescribed chart-indexed cylinder functions $w_{1,\mathrm{init}} \in C^{k+11}$ and $w_{2,\mathrm{init}} \in C^{k+4}$ on $\mathcal{C}(v_{\mathrm{lo}}, v_{\mathrm{hi}})$ that are $R_\pi$-even and stereographically transition-compatible along $\{u = 0, v = v_3\}$, the base horizon embedding $\Phi_0(0, v, X, Y) := \bigl(v,\, r_+(M_f, a_f),\, X\cos\theta - Y\sin\theta,\, X\sin\theta + Y\cos\theta\bigr)$ with $\theta = \Omega_{\cH}(M_f, a_f)(v - v_3)$ extends to an orientation-preserving local $C^{k+4}$ (hence $C^k$) cubic collar diffeomorphism $\Phi_3$ (\code{doubleNullCubicCollarPhi4}) whose pullback $\Phi_3^* g_{K,\pm}^{M_f, a_f}$ osculates the double-null gauge through order $j \le 2$ along $\{u = 0\}$ with the exact Kerr horizon Stage-0 data and prescribed terminal log-lapse derivatives $(w_{1,\mathrm{init}}, w_{2,\mathrm{init}})$ at $v_3$. Moreover, if a bridge jet $J_{\mathrm{bridge}}$ on $\mathcal{C}(v_{\mathrm{lo}}', v_{\mathrm{hi}}')$ ($[v_3 - \delta, v_3 + \delta] \subseteq [v_{\mathrm{lo}}', v_{\mathrm{hi}}']$) is $C^3$ with $\Omega_0 > 0$, $g_{22} > 0$, $\det g > 0$, and $u$-projection invariance (\code{JetDataProjInvOn4}) on $\mathcal{C}(v_{\mathrm{lo}}', v_{\mathrm{hi}}')$, satisfies $\Ric(g[J_{\mathrm{bridge}}]) = 0$ and the three transverse equations $\partial_u \Ric_{22} = \partial_u \Ric_{23} = \partial_u \Ric_{01} = 0$ along $\{u = 0\}$, agrees with the horizon Stage-0 fields on $\mathcal{C}(v_3 - \delta, v_3 + \delta)$, matches $(b_{1A}, k_{AB})$ and the \emph{same} $(w_1, w_2) = (w_{1,\mathrm{init}}, w_{2,\mathrm{init}})$ at $v = v_3$, and satisfies the trace-recovery predicate \code{TraceDeterminesCut} (\code{JetUniqueness.lean}, which recovers equality of $(h_{22}, h_{23})$ from the normal trace), then $\Phi_3$ witnesses both \code{MatchesMetricTwoJetAlong4} and \code{MapsEndToSubextremalKerrHorizon4}.
  \item \emph{Initial exterior Boyer--Lindquist collar (\code{KerrDoubleNullEnds.lean}).} Analogously, for any $(M_1, a_1)$ with $0 \le |a_1| \le M_1$, exterior sphere $(v_{K,1}, r_1)$ with $r_1 > r_+(M_1, a_1)$, and compatible cylinder data $w_{1,\mathrm{init}} \in C^{k+11}$, $w_{2,\mathrm{init}} \in C^{k+4}$, the outgoing null geodesic congruence launched orthogonally from $\{v_K = v_{K,1}, r = r_1\}$ (\code{BoyerLindquistFlow.lean}) extends to an orientation-preserving local $C^{k+4}$ (hence $C^k$) osculating cubic collar diffeomorphism $\Phi_1$ with $\partial_v r > 0$ at $v = v_1$ (\code{boyerLindquistCollarEnd\_spec}), yielding \code{MatchesMetricTwoJetAlong4} and \code{MapsStartToBoyerLindquistSphere4} under the corresponding cylinder regularity, positivity, projection-invariance, vacuum, and direct slice-matching hypotheses for $b_{1A}$, $k_{AB}$, $w_1$, $h_{22}$, $h_{23}$, and $w_2$.
\end{enumerate}
\end{proposition}

\section{Unified Fourth-Order Latitude Rigidity and Invertibility of \texorpdfstring{$Q$}{Q} and \texorpdfstring{$P$}{P}}
\label{sec:teukolsky}

Fix an oblate spin parameter $b \in (-1, 1)$ with unit-mass surface gravity $\kappa = (1 - b^2)/4 > 0$. This section establishes the central analytic result of the paper: simultaneous invertibility of the linearized first-moment operator $Q_s$ (controlling the first transverse tensor $\Delta K$ together with its trace) and the linearized second-moment operator $P_s$ (controlling the trace-free second transverse tensor $\Delta H$) at every Sobolev index $s \in \N$.

\subsection{Two-Chart \texorpdfstring{$\Sph$}{S2} Sobolev Scale, Conformal Uniformization, and Compact Perturbations}
\label{sec:sobolev-compact}

On the two-chart stereographic sphere $\Sph$ equipped with the round metric $\gamma_0$, let $\Delta := \sum_{j=1}^3 \cL_{X_j}^2$ (\code{sphereLap} in \code{SphereIntegration.lean}) be the \emph{negative-semidefinite} round Laplace--Beltrami operator ($\divop\nabla$, so eigenvalues are $-\ell(\ell+1) \le 0$ and $1 - \Delta$ is strictly positive definite). Let \code{SphereH} $s$ (\code{SphereCompletion.lean}) be the Hilbert completion of smooth global functions on $\Sph$ under the $SO(3)$ rotation-derivative inner product of order $s$. Let \code{SphereEvenH} $s \le \text{\code{SphereH}}\, s$ be the closed subspace of $R_\pi$-even functions, and let
\begin{equation}
  \mathrm{H}_{\ge 2}^{s,\mathrm{even}} := \bigl\{u \in \text{\code{SphereEvenH}}\, s : \langle 1, u \rangle_{L^2} = 0,\; \langle \omega_2, u \rangle_{L^2} = 0\bigr\}
  \qquad (\text{\code{SphereEvenL2H}}\, s),
\end{equation}
where $\omega_2(X, Y) = y_\pm(X, Y)$ is the axisymmetric $\ell = 1$ spherical harmonic (the remaining $\ell = 1$ harmonics $\omega_0, \omega_1$ are $R_\pi$-odd and hence already annihilated by evenness). Define the trace-free spin-2 potential space $\mathrm{Pot}_s := \mathrm{H}_{\ge 2}^{s,\mathrm{even}} \times \mathrm{H}_{\ge 2}^{s,\mathrm{even}}$ (\code{Potentials} $s$).

Setting $c_b := b^2 / (1 + b^2) \in [0, 1/2)$, define the radial stereographic uniformization diffeomorphism $\Theta_b : \Sph \to \Sph$ scaling squared radius by $\rho^2 \mapsto \Psi_b(\rho^2) := \rho^2 \exp\!\bigl(2 c_b \frac{1 - \rho^2}{1 + \rho^2}\bigr)$ (\code{thetaRadialPsi} in \code{SubextremalTeukolsky.lean}). As verified in \code{KillingTensors.lean}, $\Theta_b$ pulls the \emph{round} sphere metric $\gamma_0$ back conformally to the unit-mass Kerr horizon metric $g_{\cH}$:
\begin{equation}
  g_{\cH} = \Phi_b\,\Theta_b^* \gamma_0
  \label{eq:unif-conformal}
\end{equation}
for a strictly positive smooth conformal factor $\Phi_b$ on $\Sph$ (so pulling $g_{\cH}$ back to a conformal multiple of $\gamma_0$ uses $\Theta_b^{-1}$).

On the round sphere $(\Sph, \gamma_0)$, the spin-2 Hodge synthesis map $S := (\tfHess, {}^*\tfHess)$ and analysis map $A := (\divop\divop, \curlop\divop)$ satisfy the exact diagonalization identities (\code{round\_spin2\_hodge\_identities} in \code{SubextremalTeukolskyInvert.lean}, under the negative-semidefinite convention for $\Delta$):
\begin{align}
  \divop\divop(\tfHess f) &= \tfrac{1}{2}\Delta(\Delta + 2) f, & \divop\divop({}^*\tfHess f) &= 0, \nonumber\\
  \curlop\divop(\tfHess f) &= 0, & \curlop\divop({}^*\tfHess f) &= \tfrac{1}{2}\Delta(\Delta + 2) f.
  \label{eq:round-hodge}
\end{align}
Thus $A S = \diag(B, B)$ with $B := \frac{1}{2}\Delta(\Delta + 2)$, which is an isomorphism on $\mathrm{H}_{\ge 2}^{\bullet,\mathrm{even}}$ (its kernel consists precisely of $\ell \in \{0, 1\}$ harmonics), directly giving injectivity of $S$ and surjectivity of $A$ on $\mathrm{Pot}_\bullet$. Independently, injectivity of the analysis map $A = (\divop\divop, \curlop\divop)$ on all smooth symmetric trace-free 2-tensors on $(\Sph, \gamma_0)$ is proved via the spherical Bochner identity (\code{eq\_zero\_of\_divDiv\_curlDiv\_eq\_zero} in \code{KernelRegularity.lean}, using \code{RoundSmooth.lean} and \code{HodgeCompleteness.lean}); together with the fact that $R_\pi$-evenness and $\ell \ge 2$ projection annihilate no nonzero image of $A$, this yields complete kernel equivalence between the scalar operators $(Q_s, P_s)$ and the underlying tensor equations.

To define the two global bounded linear operators $Q_s$ and $P_s$ (\code{subextremalQShearCLM}, \code{subextremalPSubCLM} in \code{OperatorCovariance.lean}; conformal weights in \code{KillingTensors.lean}):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item Given potentials $(u_1, u_2) \in \mathrm{Pot}_{s+6}$ (resp.\ $\mathrm{Pot}_{s+8}$) and scalar $G \in \text{\code{SphereEvenH}}(s+4)$, form the round trace-free symmetric 2-tensor $W := \tfHess u_1 + {}^*\tfHess u_2$ and map inputs to the Kerr horizon via the conformal pullbacks
  \[
    H_{\mathrm{in}} := \Phi_b^{-1}\,\Theta_b^* W \quad (\text{\code{unifPullSym2CLM}}), \qquad
    \omega_{\mathrm{in}} := 2\cdot\Bigl(-\tfrac{1}{2}\Phi_b^{-2}(G \circ \Theta_b)\Bigr) = -\Phi_b^{-2}(G \circ \Theta_b).
  \]
  \item Apply the linearized Stage-2 Kerr operator $F_2 := \text{\code{kerrF2Sym2CLM}}(H_{\mathrm{in}}) + \text{\code{kerrF2OmegaCLM}}(\omega_{\mathrm{in}})$ (for $Q_s$) or the linearized fourth-order Stage-5 Kerr operator $F_5 := \text{\code{kerrF5CLM}}(H_{\mathrm{in}})$ (for $P_s$).
  \item Push forward with exact conformal weights $\Theta_{b,*}(\Phi_b^2 F_2^{\mathrm{tf}})$ and $\Theta_{b,*}(\Phi_b^3 \tr_{g_{\cH}} F_2)$ for $Q_s$, and $\Theta_{b,*}(\Phi_b^3 F_5^{\mathrm{tf}})$ for $P_s$; then apply $(-\frac{1}{2}\divop\divop, -\frac{1}{2}\curlop\divop)$ to the trace-free tensor and $-\frac{1}{2}\mathrm{id}$ to the already-traced scalar for $Q_s$, and $(\frac{1}{2}\divop\divop, -\frac{1}{2}\curlop\divop)$ for $P_s$, followed by the $R_\pi$-even retraction and $\ell \ge 2$ projection on the spin-2 components.
\end{itemize}
This yields the bounded linear operators
\begin{align}
  Q_s &: \mathrm{Pot}_{s+6} \times \text{\code{SphereEvenH}}(s+4) \longrightarrow \mathrm{Pot}_s \times \text{\code{SphereEvenH}}(s+2), \nonumber\\
  P_s &: \mathrm{Pot}_{s+8} \longrightarrow \mathrm{Pot}_s.
  \label{eq:Q-P-domains}
\end{align}

\begin{proposition}[Principal isomorphisms, $+1$ smoothing, and Rellich compactness]
\label{prop:compact-fredholm}
For every $|b| < 1$ and $s \in \N$, there exist continuous linear equivalences $Q_s^{\mathrm{prin}}$ (\code{qShearPrincipalEquiv}) and $P_s^{\mathrm{prin}}$ (\code{pSubPrincipalEquiv}) between the spaces in~\eqref{eq:Q-P-domains} (built from powers of $1 - \Delta$ via Lax--Milgram) such that both differences $Q_s - Q_s^{\mathrm{prin}}$ and $P_s - P_s^{\mathrm{prin}}$ factor continuously through the one-step Sobolev embedding of order $+1$, and hence are compact operators (\code{isCompactOperator\_subextremalQShearCLM\_sub\_principal}, \code{isCompactOperator\_subextremalPSubCLM\_sub\_principal}). In particular:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
  \item every element of $\ker Q_s$ or $\ker P_s$ bootstraps by $+1$ Sobolev order per step and hence is $C^\infty$ on $\Sph$;
  \item $Q_s$ (resp.\ $P_s$) is a continuous linear equivalence if and only if $\ker Q_s = \{0\}$ (resp.\ $\ker P_s = \{0\}$).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Set $D := \Delta$, $A := 1 - D$, and $B := \frac{1}{2} D(D + 2)$ (\code{SubextremalTeukolskyCompact.lean}). The operator defect $C := 2B - A^2 = 4D - 1$ has order $2$ rather than $4$, dropping two derivatives relative to $A^2$. The three scalar remainders comparing the round principal parts of $Q$ and $P$ against the Lax--Milgram operators $A^k$ satisfy the exact algebraic identities
\begin{equation}
  R_Q = \tfrac{1}{2} B - \tfrac{1}{4} A C, \qquad
  R_{P,2} = A R_Q - \tfrac{1}{2} D B, \qquad
  R_{P,1} = R_{P,2} - 2 D B,
  \label{eq:compact-remainders}
\end{equation}
expressing all three in terms of lower-order operators that factor through the one-step compact Rellich--Kondrachov embedding \code{SphereH}$(r+1) \hookrightarrow$ \code{SphereH}$(r)$ (together with lower-order curvature and spin-dependent terms from the conformal diffeomorphism $\Theta_b$ and conformal factor $\Phi_b$). Item~(i) follows by iterating $u = -(L^{\mathrm{prin}})^{-1}(L - L^{\mathrm{prin}})u$ up the Sobolev scale, and Item~(ii) follows from the compact-perturbation Fredholm alternative (\code{continuousLinearEquivOfCompactPerturbation} in \code{SphereCharts.lean}).
\end{proof}

\subsection{Transport Separation and Reduction to One Common Latitude ODE}
\label{sec:mode-reduction}

By Proposition~\ref{prop:compact-fredholm}(i), any element of $\ker Q_s$ or $\ker P_s$ is $C^\infty$ on $\Sph$. Since the spherical Bochner injectivity of $(\divop\divop, \curlop\divop)$ on smooth symmetric trace-free 2-tensors (\code{eq\_zero\_of\_divDiv\_curlDiv\_eq\_zero} in \code{KernelRegularity.lean}) combines with $R_\pi$-evenness, $\ell \ge 2$ completeness, and the nonvanishing conformal weights $\Phi_b > 0$, vanishing of the projected outputs in $Q_s$ (resp.\ $P_s$) implies vanishing of the underlying Kerr horizon tensor equations $F_2 = 0$ (resp.\ $F_5^{\mathrm{tf}} = 0$) globally on $\Sph$ (\code{SubextremalTeukolskyKernel.lean}). Smoothness on both stereographic charts together with $R_\pi$-evenness decomposes any smooth kernel solution into azimuthal Fourier modes $e^{i m \varphi}$ with $m = 2k$ ($k \in \Z$), where smoothness across the North and South poles $(X, Y) = (0, 0)$ forces the two helicity amplitudes to carry the exact polar factors
\begin{equation}
  w_k(z) := (1 - z)^{|k+1|}(1 + z)^{|k-1|}, \qquad
  w_{-k}(z) := (1 - z)^{|k-1|}(1 + z)^{|k+1|},
  \label{eq:polar-weights}
\end{equation}
and forces the scalar lapse mode to carry the polar factor $(1 - z^2)^{|k|}$ times functions smooth up to the closed interval $[-1, 1]$ (\code{ModeReduction.lean}, \code{LatitudeKernel.lean}).

\begin{proposition}[Mode jet separation and lapse elimination]
\label{prop:mode-reduction}
Fix $|b| < 1$ and an even integer $m = 2k \in 2\Z$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item Along $\{u = 0\}$, the normal $u$-derivatives of a separated mode with Killing rate $\alpha$ satisfy $(\partial_u^j f)|_{u=0} = e^{(\alpha + j\kappa)(v - 1) + i m \varphi} a_j(z)$ as functions of latitude $z = \cos\theta \in (-1, 1)$ (\code{ModeJet.Represents}). Exact finite-convolution product and inversion/exponentiation recurrences (\code{ModeJet.lean}, \code{ExpansionNormal.lean}) reduce the separated cylindrical Stage-2 and Stage-5 operators on the Kerr horizon to explicit differential-algebraic equations in $z$, verified inside the Lean kernel across all three tensor components (meridional, mixed, azimuthal) in \code{ExpansionCheck.lean}, \code{MomentMeridian.lean}, \code{MomentMixed.lean}, and \code{MomentAzimuth.lean}.
  \item Eliminating the lapse amplitude $w$ from the separated first-moment system \code{FirstMoment} $b\,m\,a\,g\,w$ (\code{FirstMoment.reduce} in \code{LatitudeSystem.lean}) yields the exact same coupled fourth-order latitude equation \code{PairEquation} $b\,m\,\delta\,a\,g$ satisfied by the separated second-moment system, with gap parameter
  \begin{equation}
    \delta = \frac{1 - b^2}{2} \quad\text{for } Q, \qquad
    \delta = 1 - b^2 \quad\text{for } P,
    \label{eq:delta-values}
  \end{equation}
  both lying in $[0, 1 - b^2]$. Moreover, if $a = g = 0$ in \code{FirstMoment}, then $w = 0$ (\code{FirstMoment.lapse}).
  \item Reversing $(b, m) \mapsto (-b, -m)$ and swapping $(a, g) \mapsto (g, a)$ is an involution of \code{PairEquation} $b\,m\,\delta$ (\code{PairEquation.swap}), reducing $m < 0$ to $m \ge 0$.
\end{enumerate}
\end{proposition}

Explicitly, after factoring out the pair of polar weights $(w_k, w_{-k})$ in~\eqref{eq:polar-weights} and applying the invertible complex frame multiplier (\code{rotate} in \code{LatitudePoles.lean})
\begin{equation}
  \mu_{b, m, \delta}(z) := \exp\!\left(\frac{m b^2 - i b \delta}{1 + b^2}\,z\right)\frac{1 - i b z}{1 + i b z}
  \label{eq:frame-multiplier}
\end{equation}
to the first helicity (and $\mu_{-b, -m, \delta}(z)$ to the second), every smooth separated kernel mode at $m \ge 0$ produces functions $f, g \in C^\infty([-1, 1], \C)$ (smooth up to both endpoints $z = \pm 1$) satisfying the coupled fourth-order Euler system (\code{System} in \code{LatitudeRotation.lean})
\begin{equation}
  \mathcal{E}_4^{\sigma_1, -1; n, p} f(z) = -c(z)\,g(z), \qquad
  \mathcal{E}_4^{\sigma_2, 1; n, p} g(z) = -c(-z)\,f(z)
  \qquad (z \in (-1, 1)),
  \label{eq:common-system}
\end{equation}
where for a sign $\sigma_{\mathrm{e}} \in \{+1, -1\}$ and $r \in \N$ we define the first-order one-sided Euler operator
\begin{equation}
  (E_{\sigma_{\mathrm{e}}, r} u)(z) := (\sigma_{\mathrm{e}} + z)\,u'(z) + r\,u(z)
  \qquad (\text{\code{euler}}\,\sigma_{\mathrm{e}}\,r\,u),
  \label{eq:euler-def}
\end{equation}
and the four-factor iterated Euler operator
\begin{equation}
  \mathcal{E}_4^{\sigma_1, \sigma_2; n, p} := E_{\sigma_1, n+1} \circ E_{\sigma_1, n+2} \circ E_{\sigma_2, p+1} \circ E_{\sigma_2, p+2}
  \qquad (\text{\code{four}}\,\sigma_1\,\sigma_2\,n\,p),
  \label{eq:four-def}
\end{equation}
with signs and indices given by (writing $m = 2\ell + 2$ for positive even $m$, i.e.\ $k = \ell + 1$ with $\ell \in \N$):
\begin{align*}
  m = 0:\quad & (\sigma_1, \sigma_2, n, p) = (1, -1, 2, 0), \\
  m = 2\ell + 2 \ge 2:\quad & (\sigma_1, \sigma_2, n, p) = (-1, 1, 2\ell, 2\ell + 2) \quad (\text{note } n = 2\ell = m - 2 \text{ is even}),
\end{align*}
and complex coupling function (\code{coupling} in \code{LatitudePhase.lean})
\begin{equation}
  c(z) := 6(\delta + i b m)\,\exp\!\left(2z\,\frac{m b^2 - i b \delta}{1 + b^2}\right).
  \label{eq:coupling-def}
\end{equation}

\subsection{Non-Rotating / Axisymmetric Rigidity (\texorpdfstring{$bm = 0$}{bm = 0})}
\label{sec:bm-zero}

\begin{lemma}[One-sided Euler estimate and $bm = 0$ rigidity]
\label{lem:euler-rigidity}
Let $f, g \in C^\infty([-1, 1], \C)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Single Euler factor (\code{euler\_bound} in \code{LatitudeEuler.lean}).} For $\sigma_{\mathrm{e}} \in \{+1, -1\}$, $r \in \N$, and $B \ge 0$, if $|(E_{\sigma_{\mathrm{e}}, r+1} f)(z)| \le (r + 1) B$ for all $z \in (-1, 1)$, then $|f(z)| \le B$ for all $z \in (-1, 1)$.
  \item \emph{Four-factor gap (\code{four\_bound} and \code{coupled\_zero} in \code{LatitudeFour.lean}).} Let $\sigma_1, \sigma_2, \tau_1, \tau_2 \in \{+1, -1\}$ and $n, p \in \N$ satisfy the gap inequality
  \begin{equation}
    (n + 1)(n + 2)(p + 1)(p + 2) \ge 24
    \label{eq:euler-gap}
  \end{equation}
  (which holds for $(n, p) = (2\ell, 2\ell + 2)$ for all $\ell \in \N$ and for $(n, p) = (2, 0)$). If $|\mathcal{E}_4^{\sigma_1, \sigma_2; n, p} f(z)| \le 6|g(z)|$ and $|\mathcal{E}_4^{\tau_1, \tau_2; n, p} g(z)| \le 6|f(z)|$ for all $z \in (-1, 1)$, then $f \equiv 0$ and $g \equiv 0$ on $[-1, 1]$.
  \item In particular, when $bm = 0$ and $\delta \in [0, 1 - b^2]$, every solution $(f, g) \in C^\infty([-1, 1], \C)^2$ of~\eqref{eq:common-system} vanishes identically on $(-1, 1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), consider the smooth real function $h(z) := (1 + \sigma_{\mathrm{e}} z)^{r+1}\bigl(|f(z)|^2 - B^2\bigr)$ on $[-1, 1]$ (using $|f|^2$ guarantees smoothness even at zeros of $f$, while $(1 + \sigma_{\mathrm{e}} z)^{r+1}$ vanishes at $z = -\sigma_{\mathrm{e}}$ and is positive on $(-1, 1)$). For $z \in (-1, 1)$,
\[
  \sigma_{\mathrm{e}}\,h'(z) = (1 + \sigma_{\mathrm{e}} z)^r\Bigl[(r + 1)\bigl(|f(z)|^2 - B^2\bigr) + 2(\sigma_{\mathrm{e}} + z)\,\operatorname{Re}\bigl(\overline{f(z)} f'(z)\bigr)\Bigr].
\]
By Cauchy--Schwarz and the hypothesis $|(\sigma_{\mathrm{e}} + z)f'(z) + (r+1)f(z)| \le (r+1)B$,
\[
  (r + 1)|f(z)|^2 + (\sigma_{\mathrm{e}} + z)\operatorname{Re}\bigl(\overline{f(z)}f'(z)\bigr)
  = \operatorname{Re}\bigl(\overline{f(z)}\,(E_{\sigma_{\mathrm{e}}, r+1} f)(z)\bigr)
  \le (r + 1) B |f(z)|.
\]
Doubling this inequality and subtracting $(r + 1)(|f(z)|^2 + B^2)$ from both sides yields
\[
  (r + 1)\bigl(|f(z)|^2 - B^2\bigr) + 2(\sigma_{\mathrm{e}} + z)\operatorname{Re}\bigl(\overline{f(z)} f'(z)\bigr)
  \le -(r + 1)\bigl(|f(z)| - B\bigr)^2 \le 0,
\]
so $\sigma_{\mathrm{e}}\,h'(z) \le 0$ on $(-1, 1)$. If $\sigma_{\mathrm{e}} = +1$, $h$ is nonincreasing from $h(-1) = 0$; if $\sigma_{\mathrm{e}} = -1$, $h$ is nondecreasing to $h(1) = 0$. In either case $h(z) \le 0$ on $(-1, 1)$, and dividing by $(1 + \sigma_{\mathrm{e}} z)^{r+1} > 0$ gives $|f(z)| \le B$.

For~(2), let $M := \max_{z \in [-1, 1]} \max(|f(z)|, |g(z)|) \ge 0$. On $(-1, 1)$, $|\mathcal{E}_4^{\sigma_1,\sigma_2;n,p} f(z)| \le 6M \le (n+1)(n+2)(p+1)(p+2)\,\frac{M}{4}$ by~\eqref{eq:euler-gap}. Applying Item~(1) four times in succession (with $r = n, n+1, p, p+1$) yields $|f(z)| \le M/4$ on $(-1, 1)$; symmetrically $|g(z)| \le M/4$ on $(-1, 1)$. By continuity on $[-1, 1]$, $M \le M/4$, hence $M = 0$.

For~(3), when $bm = 0$, we have $mb^2 = b(bm) = 0$, so the exponential factor $\exp\bigl(\pm 2z\frac{mb^2 - i b \delta}{1+b^2}\bigr) = \exp\bigl(\mp \frac{2 i b \delta z}{1+b^2}\bigr)$ in~\eqref{eq:coupling-def} has purely imaginary exponent (hence unit modulus), giving $|c(\pm z)| = 6\delta \le 6(1 - b^2) \le 6$ (\code{coupling\_bound} in \code{LatitudeRigidity.lean}). Thus Item~(2) applies directly with $(n, p) = (2, 0)$ (when $m = 0$) or $(n, p) = (2\ell, 2\ell+2)$ (when $m = 2\ell+2 \ge 2$ and $b = 0$).
\end{proof}

\subsection{Rotating Non-Axisymmetric Rigidity (\texorpdfstring{$b \neq 0, m \ge 2$}{b != 0, m >= 2}) and Fredholm Equivalences}
\label{sec:rotating-rigidity}

\begin{lemma}[Sharp rotational phase positivity on \texorpdfstring{$[-1, 1]$}{[-1,1]}]
\label{lem:phase-sign}
For every $b \in (-1, 1) \setminus \{0\}$, every $m \ge 2$, every $\delta \in [0, 1 - b^2]$, and every $z \in [-1, 1]$, the coupling function $c(z)$ in~\eqref{eq:coupling-def} satisfies
\begin{equation}
  b\,\operatorname{Im} c(z) > 0.
  \label{eq:coupling-sign}
\end{equation}
\end{lemma}

\begin{proof}
Set $t := |b| \in (0, 1)$ and $u := 2z\frac{m b^2 - i b \delta}{1 + b^2}$, with imaginary part $\theta := \operatorname{Im} u = -\frac{2 b \delta z}{1 + b^2}$ (\code{LatitudePhase.lean}). Since $\delta \in [0, 1 - t^2]$ and $|z| \le 1$, we have
\[
  |\theta| \le \frac{2 t (1 - t^2)}{1 + t^2}.
\]
We claim the elementary rational gap
\begin{equation}
  \frac{(1 - t^2)^2}{1 + t^2} < 1 - \frac{1}{2}\left(\frac{2 t (1 - t^2)}{1 + t^2}\right)^2
  \qquad (0 < t < 1).
  \label{eq:rational-gap}
\end{equation}
Indeed, multiplying the difference of the right- and left-hand sides by $(1 + t^2)^2 > 0$ gives
\[
  (1 + t^2)^2 - 2 t^2 (1 - t^2)^2 - (1 - t^2)^2(1 + t^2)
  = t^2\bigl(1 + 3 t^2 + 3 t^2(1 - t^2)\bigr) > 0.
\]
Using $\cos\theta \ge 1 - \theta^2/2$ and~\eqref{eq:rational-gap}, we obtain
\[
  \cos\theta \ge 1 - \frac{\theta^2}{2}
  \ge 1 - \frac{1}{2}\left(\frac{2 t (1 - t^2)}{1 + t^2}\right)^2
  > \frac{(1 - t^2)^2}{1 + t^2} > 0.
\]
Therefore, using $|\sin\theta| \le |\theta|$ and $m \ge 2$,
\[
  \delta\,|\sin\theta|
  \le (1 - t^2)\,\frac{2 t (1 - t^2)}{1 + t^2}
  = 2 t\,\frac{(1 - t^2)^2}{1 + t^2}
  < 2 t\,\cos\theta
  \le t m\,\cos\theta.
\]
Multiplying by $t = |b| > 0$ yields $|b|\,\delta\,|\sin\theta| < b^2 m\,\cos\theta$, hence $b(\delta\sin\theta + b m \cos\theta) > 0$. Since
\[
  b\,\operatorname{Im} c(z)
  = 6\,e^{\operatorname{Re} u}\,b\bigl(\delta\sin\theta + b m \cos\theta\bigr),
\]
and $e^{\operatorname{Re} u} > 0$, inequality~\eqref{eq:coupling-sign} holds for all $z \in [-1, 1]$ (\code{coupling\_sign}).
\end{proof}

\begin{theorem}[Symplectic boundary-flux rigidity and Fredholm invertibility of $Q_s, P_s$]
\label{thm:Q-P-invert}
For every oblate spin parameter $b \in (-1, 1)$ and every Sobolev index $s \in \N$:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item Every closed-interval smooth solution $(f, g) \in C^\infty([-1, 1], \C)^2$ of~\eqref{eq:common-system} with $b \neq 0$, $m = 2\ell + 2 \ge 2$, $n = 2\ell$ even, $p = n + 2$, $\sigma_1 = -1$, $\sigma_2 = 1$, and $\delta \in [0, 1 - b^2]$ vanishes identically on $(-1, 1)$ (\code{rotating\_zero}).
  \item Both operators $Q_s$ and $P_s$ in~\eqref{eq:Q-P-domains} have trivial kernel and are continuous linear equivalences (\code{firstMomentEquiv}, \code{secondMomentEquiv} in \code{FirstMomentEquiv.lean}, \code{SecondMomentEquiv.lean}).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), define the polar-weighted amplitudes on $[-1, 1]$ (\code{LatitudeRotation.lean}):
\begin{equation}
  F(z) := (z - 1)^{n+4} f(z), \qquad G(z) := (z + 1)^{n+4} g(z).
\end{equation}
(Since $n = m - 2$ is even, $(z - 1)^{n+4} = (1 - z)^{m+2}$.) For any $\sigma_{\mathrm{e}} \in \{-1, 1\}$, $r \in \N$, and $u \in C^\infty([-1, 1], \C)$, the product rule gives $\frac{d}{dz}\bigl((\sigma_{\mathrm{e}} + z)^{r+1} u(z)\bigr) = (\sigma_{\mathrm{e}} + z)^r (E_{\sigma_{\mathrm{e}}, r+1} u)(z)$ (\code{weighted\_step}). Iterating four times with $r = n+3, n+2, n+1, n$ proves (\code{weighted\_flat\_fourth}) that $F$ vanishes through order $3$ at $z = +1$ ($F(1) = F'(1) = F''(1) = F'''(1) = 0$), $G$ vanishes through order $3$ at $z = -1$ ($G(-1) = G'(-1) = G''(-1) = G'''(-1) = 0$), and
\begin{align}
  F^{(4)}(z) &= (z - 1)^n\,\mathcal{E}_4^{-1, -1; n, n+2} f(z) = -(z - 1)^n c(z)\,g(z), \nonumber\\
  G^{(4)}(z) &= (z + 1)^n\,\mathcal{E}_4^{1, 1; n, n+2} g(z) = -(z + 1)^n c(-z)\,f(z).
  \label{eq:FG-fourth}
\end{align}
Introduce the symplectic boundary flux
\begin{equation}
  J(z) := b\,\operatorname{Im}\!\Bigl(F'''(z)\overline{G(z)} - F''(z)\overline{G'(z)} + F'(z)\overline{G''(z)} - F(z)\overline{G'''(z)}\Bigr).
  \label{eq:symplectic-flux}
\end{equation}
Differentiating $J$ on $(-1, 1)$ cancels all intermediate-order derivative pairings identically (\code{flux\_deriv}), leaving
\[
  J'(z) = b\,\operatorname{Im}\!\Bigl(F^{(4)}(z)\overline{G(z)} - F(z)\overline{G^{(4)}(z)}\Bigr).
\]
Substituting~\eqref{eq:FG-fourth} and using $\operatorname{Im}\bigl(-\alpha |y|^2 + \overline{\beta}|x|^2\bigr) = -(\operatorname{Im}\alpha)\,|y|^2 - (\operatorname{Im}\beta)\,|x|^2$ gives
\begin{equation}
  J'(z) = -\Bigl(A(z)\,|g(z)|^2 + B(z)\,|f(z)|^2\Bigr),
  \label{eq:flux-monotone}
\end{equation}
where
\[
  A(z) := (z - 1)^n (z + 1)^{n+4}\,b\,\operatorname{Im} c(z), \qquad
  B(z) := (z - 1)^{n+4} (z + 1)^n\,b\,\operatorname{Im} c(-z).
\]
Because $n = 2\ell$ is even, both $(z - 1)^n > 0$ and $(z - 1)^{n+4} > 0$ on $(-1, 1)$, as are $(z + 1)^n > 0$ and $(z + 1)^{n+4} > 0$. By Lemma~\ref{lem:phase-sign}, $b\,\operatorname{Im} c(\pm z) > 0$ on $(-1, 1)$, so $A(z) > 0$ and $B(z) > 0$ everywhere on $(-1, 1)$. Consequently $J'(z) \le 0$ on $(-1, 1)$, so $J$ is nonincreasing on $[-1, 1]$. On the other hand, third-order flatness of $F$ at $+1$ and of $G$ at $-1$ gives $J(-1) = 0$ and $J(+1) = 0$. Therefore $J \equiv 0$ on $[-1, 1]$, whence $J'(z) = 0$ on $(-1, 1)$ (\code{balance\_rigidity}), and~\eqref{eq:flux-monotone} with $A, B > 0$ forces $f(z) = g(z) = 0$ for every $z \in (-1, 1)$.

For~(2), let $u \in \ker Q_s$ or $u \in \ker P_s$. By Proposition~\ref{prop:compact-fredholm}(i), $u \in C^\infty(\Sph)$, and spherical Bochner Hodge injectivity (\code{eq\_zero\_of\_divDiv\_curlDiv\_eq\_zero}) together with $R_\pi$-evenness and $\ell \ge 2$ completeness recovers the Kerr horizon tensor equations on $\Sph$ (\code{SubextremalTeukolskyKernel.lean}). Decomposing into even azimuthal modes $m = 2k \in 2\Z$ with polar weights~\eqref{eq:polar-weights} and smooth closed-interval amplitudes on $[-1, 1]$, Proposition~\ref{prop:mode-reduction} reduces each mode to \code{PairEquation} $b\,m\,\delta$ with $\delta \in \{(1-b^2)/2, 1-b^2\} \subseteq [0, 1 - b^2]$, and by swap symmetry we reduce $m < 0$ to $m \ge 0$. Lemma~\ref{lem:euler-rigidity}(3) handles $bm = 0$, and Item~(1) handles $b \neq 0$, $m \ge 2$ (\code{even\_zero}, \code{first\_moment\_kernel}, \code{second\_moment\_kernel} in \code{LatitudeKernel.lean}, which also recovers vanishing lapse $w = 0$ for $Q_s$). Thus $\ker Q_s = \{0\}$ and $\ker P_s = \{0\}$, so Proposition~\ref{prop:compact-fredholm}(ii) yields continuous linear equivalences $Q_s^{-1}$ and $P_s^{-1}$ for every $s \in \N$.
\end{proof}

\section{Entrance Setup, Sacrificial Tail, and 14-Window Central Torsion Control}
\label{sec:entrance-central}

Fix $b \in (-1, 1)$, $k \ge 4$, $n := k + 40$, $s := n + 5 = k + 45$, and initial exterior Boyer--Lindquist sphere data $(M_1, a_1, v_{K,1}, r_1)$ with $0 \le |a_1| \le M_1$ and $r_1 > r_+(M_1, a_1)$. We construct the unit-final-mass bridge on the $v$-axis before rescaling back by $\sigma = M_f = \mu^{-1}$.

\subsection{Entrance Threshold \texorpdfstring{$\mu_0$}{mu0}, Area Junction, and Sacrificial Focusing Tail}
\label{sec:entrance}

Working at unit final mass $(1, a(b))$, rescaling the initial data by $\mu = M_f^{-1} > 0$ shrinks the initial sphere radius $\mu r_1$ and area by $\mu$ and $\mu^2$ respectively, while the unit-mass Kerr horizon has fixed positive area $8\pi r_+(1, a(b)) = \frac{16\pi}{1 + b^2}$. Adapting the area junction and focusing-tail architecture of Czimek~\cite[Lemma~5.2 and \S 6.1]{Czimek2026} (and \S 6 for the rotating tail) to our subextremal target family:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Initial Boyer--Lindquist collar (\code{BLNativeSetup.lean}).} Around $v = -4$, \code{exists\_nativeBL} attaches the outgoing null collar from $(M_1, a_1, v_{K,1}, r_1)$ (rescaled by $\mu$) with strictly positive outgoing radial velocity $\partial_v r > 0$.
  \item \emph{Expanding optical connectors and area junction (\code{AreaJunction.lean}, \code{JunctionIntrinsic.lean}, \code{OpticalPairs.lean}, \code{EntranceSetup.lean}).} Because the $\mu$-rescaled initial area is arbitrarily small for $\mu \le \mu_0$, \code{AreaJunction.join\_left\_collar} smoothly connects the expanding initial collar across the left connector by solving (at each fixed angle on $\Sph$) for a $v$-constant middle velocity matching the endpoint conformal radius difference, entering the central control strip $v \in [-1, 14]$ with prescribed smooth expanding geometry.
  \item \emph{Sacrificial focusing tail} (\code{FixedTailGeometry.lean}, \code{AffineTailData.lean}). On $v \in (17, 21)$ (carrying two $R_\pi$-even shear windows centered at $18$ and $19$), \code{backwardMotion\_spec} (\code{GeneralBackwardOptics.lean}) solves the backward second-order Raychaudhuri ODE for the radius factor $Y_0$ and velocity $Y_1$,
  \begin{equation}
    Y_0' = Y_1, \qquad Y_1' = \frac{2\,\partial_v \Omega}{\Omega}\,Y_1 - \frac{1}{8}\,|\hat{\chi}|^2\,Y_0,
    \label{eq:backward-ray}
  \end{equation}
  where $|\hat{\chi}|^2$ denotes the shear-squared scalar \code{sphereMetricVShearSq4}, with terminal values $(Y_0, Y_1) = (R_{\mathrm{aff}},\, \kappa\alpha\,\partial_V R_{\mathrm{aff}})$ at the neck $v = 20$ (passing smoothly through the reference state $(1, 0)$ at the full reference state $x = 0$).
\end{enumerate}
Packaging these components together with the canonical parameter projection $R : X \to \mathrm{Pot}_{s+8}$ and affine neck functional $a : X \times \mathrm{Ctrl}_s \to \R$ fixed in \code{Solution.lean}, \code{exists\_entranceSetup} (\code{EntranceSetup.lean}) produces a threshold $\mu_0 > 0$ (depending on $b, s, R, a, M_1, a_1, r_1, v_{K,1}$, hence on $k, M_1, a_1, v_{K,1}, r_1, \chi_f$ once $R, a, s$ are fixed) such that for \emph{every} $0 < \mu \le \mu_0$, \code{E.connectors} $\mu$ yields smooth expanding optical connectors bridging the $\mu$-rescaled initial sphere at $v = -4$ to the neck at $v = 20$.

\subsection{Exact 14-Window Central Torsion and Optical-Budget Control}
\label{sec:central-control}

Across the central strip $v \in [-1, 14]$, the bridge must locally (for parameter $x$ in a neighborhood of $0$ in a Banach space $X$) realize both a prescribed $e^v$-density-weighted, $R_\pi$-invariant integrated torsion jump one-form $T$ on $\Sph$ (whose Cartesian components in each stereographic chart are odd under $(X, Y) \mapsto (-X, -Y)$; \code{CentralShiftMatch.lean}, \code{OpticalTorsion.lean}, \code{WindowGradient.lean}) and a prescribed (generally angle-dependent) $R_\pi$-even optical-budget shift $D$, while keeping the integrated scalar potential equal to a spatial constant $M$ on $\Sph$ so that $dM = 0$ prevents gradient contamination of the integrated torsion.

\begin{proposition}[Local exact 14-window central torsion and optical-budget control]
\label{prop:central-14}
Let $X$ be a normed real vector space and $r \in \N$. Suppose $T(\beta, x, p)$ is a chart-indexed torsion target covector whose components satisfy the smooth Hilbert-scale cut representation \code{CutRep} $\beta\, r$ (smoothly valued in \code{SphereH}$(r+5)$) and are eventually odd under $(X, Y) \mapsto (-X, -Y)$ and stereographically covector-compatible on $\{1/4 < |p|^2 < 4\}$ for $x \in \mathcal{N}(0)$, and let $D(\beta, x, p)$ satisfy \code{CutRep} $\beta\,(r+1)$ (smoothly valued in \code{SphereH}$(r+6)$) with eventual $R_\pi$-evenness and stereographic compatibility for $x \in \mathcal{N}(0)$. Then there exist constants $L > 0$, $M \in \R$ and a family of $14 = 2(2 + 3) + 4$ disjoint compactly supported $R_\pi$-even shear windows of class $r + 1$ on $[-1, 14]$ (with each waveform supported within radius $1/16$ of its integer center $c_j$, hence inside $[c_j - 1/4, c_j + 1/4]$; \code{exact\_central\_control} in \code{CentralExactControl.lean}, assembled in \code{GlobalMomentAssembly.lean}) such that:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
  \item eventually for $x \in \mathcal{N}(0)$ and all $\beta \in \{+,-\}$, $|p|^2 < 4$,
  \begin{equation}
    \text{\code{opticalBill}}(\beta, x, p) = L + D(\beta, x, p), \qquad
    \text{\code{scalarPotential}}(\beta, x, p) = M;
    \label{eq:central-budgets}
  \end{equation}
  \item for every admissible auxiliary optical base profile $C(\beta, x, p)$ satisfying \code{CutRep} $\beta\,(r+1)$, the uniform lower-bound condition \code{CutLower}, and eventual stereographic compatibility on $\{p \neq 0\}$ for $x \in \mathcal{N}(0)$, one has eventually for $x \in \mathcal{N}(0)$ and all $\beta \in \{+,-\}$, $|p|^2 < 4$,
  \begin{equation}
    \text{\code{fullMoment}}(C, \beta, x, -1, 14, p) = T(\beta, x, p).
    \label{eq:central-moment}
  \end{equation}
\end{enumerate}
In the gluing assembly (\code{CentralControlAssembly.lean}), this local result is applied near $x = 0$ to the density-weighted connector torsion difference $T = \mathrm{torsion}_R(14) - \mathrm{torsion}_L(-1)$ and budget shift $D = \log\Omega_R(14) - \log\Omega_L(-1) - \frac{15}{4}$.
\end{proposition}

\begin{proof}[Proof outline]
Multiply the target torsion covector $T$ by the two-chart stereographic partition of unity $\psi_{\mathrm{stereo}}$ (\code{partitioned\_input}). The 14 windows are placed at integer centers $0, \dots, 13$ as follows (\code{CentralControlPack.lean}): South chart uses disk-inverse windows $0, 1$, annular windows $2, 3, 4$, and reservoir windows $10, 12$; North chart uses disk-inverse windows $5, 6$, annular windows $7, 8, 9$, and reservoir windows $11, 13$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{2 disk-inverse windows per chart (centers $0, 1$ and $5, 6$; \code{TorsionInverse.lean}):} \code{Disk.inverse} solves the divergence system $\partial_X a + \partial_Y c = w u_1$, $\partial_X c - \partial_Y a = w u_2$ (with conformal area weight $w = 4/(1+\rho^2)^2$) on the disk via an odd Poisson solver (\code{OddPoisson.solve}), gaining $+1$ Sobolev derivative.
  \item \emph{3 annular quadratic-gradient windows per chart (centers $2, 3, 4$ and $7, 8, 9$; \code{AnnularTorsion.lean}):} cutting off the two disk controls to compact support leaves an annular error with \emph{odd Cartesian components} supported in $\{2 \le X^2 + Y^2 \le 3\}$ inside $\{1/16 < X^2 + Y^2 < 13/4\}$. Using three compactly supported even quadratic baselines $\chi \cdot (X^2/2,\, XY,\, Y^2/2)$ (whose gradients are odd), \code{annularCoeff\_spec} represents every smooth annular error with odd Cartesian components exactly via smooth $R_\pi$-even coefficients, canceling the cutoff error with a minus sign.
  \item \emph{4 scalar reservoir windows (South: early $10$, late $12$; North: early $11$, late $13$):} each chart receives one early and one late reservoir window; together they absorb the spatially varying optical energy generated by the first 10 torsion windows and match both $\text{\code{opticalBill}} = L + D(\beta, x, p)$ and the spatially constant $\text{\code{scalarPotential}} = M$ so that $dM = 0$.
\end{itemize}
Integrating the 8-stage vacuum solver of Proposition~\ref{prop:jet-solver} from $v = -4$ through the 14 central windows to the neck $v = 20$ produces the early vacuum 3-jet \code{E.fullHistory} (\code{EarlyFullHistory.lean}).
\end{proof}

\section{Block-Triangular Nonlinear Correction, Trace Closure, and Physical Assembly}
\label{sec:nonlinear-assembly}

Having constructed the early bridge \code{E.fullHistory} up to the neck $v = 20$ for every $\mu \le \mu_0$, we now attach the nonlinear terminal horizon family, cancel both transverse tensor defects $(\Delta K, \Delta H)$ simultaneously at a positive neck parameter $\alpha > 0$, paste the two vacuum 3-jets across an open overlap, and restore the physical Kerr mass $M_f = \mu^{-1}$.

\subsection{Block-Triangular Two-Channel Contraction and Normal Ricci Trace Closure}
\label{sec:contraction}

With $n = k + 40$ and $s = n + 5 = k + 45$, define the two-channel control and terminal error Banach spaces (\code{MomentMaps.lean}, \code{KerrCorrection.lean}):
\begin{align*}
  \mathrm{Ctrl}_s &:= \bigl(\mathrm{Pot}_{s+8} \times \text{\code{SphereEvenH}}(s+6)\bigr) \times \mathrm{Pot}_{s+8}, \\
  \mathrm{Err}_s &:= \bigl(\mathrm{Pot}_{s+2} \times \text{\code{SphereEvenH}}(s+4)\bigr) \times \mathrm{Pot}_s,
\end{align*}
and the external parameter space $X := \R \times \mathrm{Pot}_{s+8}$ with state space $\mathrm{State}_s := X \times \mathrm{Ctrl}_s$, where the first real coordinate $a(x) \in \R$ is the \emph{affine neck parameter} $\alpha$.

In unit-mass Killing time $v$ (related to affine time by $\text{\code{killingTime}}\,\kappa\,t = e^{\kappa(t - 1)}$), the native nonlinear history $A(x)$ (\code{E.nativeHistory}, constructed from \code{E.affineHistory} in \code{FinalAffineHistory.lean} and \code{NativeHistory.lean}) places its first- and second-moment control waveforms $f_1(v - 1), f_2(v - 1)$ inside $[15/16, 17/16]$ (\code{PulseWaveform.lean}), has an early quiet region $1/2 < v \le 7/8$ on which the first variations of $K, w_1, H$ vanish along every control direction satisfying $a(t w) = 0$ (\code{native\_start\_quiet} in \code{NativePulseData.lean}), and is quiet again on the right region $(9/8, 3/2)$. Writing $\mathcal{L}_f(a) := \int_{-1/4}^{1/4} e^{-a t} f(t)\,dt$, the two waveforms and an auxiliary reference waveform are constructed from a compact positive seed by setting (\code{PulseOutput.lean})
\begin{equation}
  d := \bigl(\kappa\,\mathcal{L}_{f_1}(-2\kappa)\bigr)^{-1}, \qquad
  f_2 := d\,(\partial_t + \kappa)^2 f_1, \qquad
  f_{\mathrm{ref}} := -d\,f_1,
  \label{eq:pulse-construction}
\end{equation}
which satisfy the weighted Laplace moment normalizations and quadratic pencil nullity
\begin{equation}
  \mathcal{L}_{f_1}(-\kappa) = 1, \quad
  \mathcal{L}_{f_2}(-\kappa) = 0, \quad
  \mathcal{L}_{f_2}(-2\kappa) = \kappa, \quad
  \mathcal{L}_{f_2 + \lambda^2 f_{\mathrm{ref}}}(\lambda - \kappa) = 0 \;\; (\forall \lambda \in \R).
  \label{eq:laplace-moments}
\end{equation}
At the evaluation cut $v = 5/4$ (\code{Correction.terminal} in \code{TerminalTensor.lean}), define the two gauge-covariant terminal transverse tensor defects relative to the reference Kerr horizon history $A(0)$:
\begin{align}
  \Delta K(x) &:= K\bigl(A(x)\bigr)\big|_{v=5/4} - K\bigl(A(0)\bigr)\big|_{v=5/4}, \nonumber\\
  \Delta H(x) &:= H\bigl(A(x)\bigr)\big|_{v=5/4} - H\bigl(A(0)\bigr)\big|_{v=5/4} \nonumber\\
    &\qquad - 2\Bigl(w_1\bigl(A(x)\bigr)\big|_{v=5/4} - w_1\bigl(A(0)\bigr)\big|_{v=5/4}\Bigr)\,K\bigl(A(0)\bigr)\big|_{v=5/4}.
  \label{eq:defects-KH}
\end{align}
Applying the conformally weighted spin-2 Hodge and trace measurement maps (\code{measureK}, \code{measureH} in \code{MomentMaps.lean}, using the exact conformal weights of Section~\ref{sec:sobolev-compact}) to $\Delta K$ and $\Delta H$ at $v = 5/4$ defines the nonlinear residual $\mathcal{R} : X \times \mathrm{Ctrl}_s \to \mathrm{Err}_s$.

\begin{proposition}[Block-lower-triangular Banach contraction, cut recovery, and trace closure]
\label{prop:contraction-trace}
Let $b \in (-1, 1)$ and $n = k + 40$, $s = n + 5$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{Lower-triangular differential and intermediate cancellation} (\code{PulseOutput.lean}, \code{IntermediateCancellation.lean}, \code{NativePulseData.lean}, \code{BlockCorrection.lean}). At $(0, 0) \in X \times \mathrm{Ctrl}_s$ (where $\alpha = 0$), $\mathcal{L}_{f_1}(-\kappa) = 1$ makes the first-moment channel reproduce $Q_{s+2}$. For the second-moment channel, the quadratic pencil identity $\mathcal{L}_{f_2 + \lambda^2 f_{\mathrm{ref}}}(\lambda - \kappa) = 0$ in~\eqref{eq:laplace-moments} cancels both the intermediate $K$-moments and the terminal first variation of $w_1$ (\code{Pencil.quiet} in \code{IntermediateCancellation.lean}), so that $\mathcal{L}_{f_2}(-\kappa) = 0$ leaves $\Delta K$ undisturbed at first order while $\mathcal{L}_{f_2}(-2\kappa) = \kappa$ reproduces $P_s$ without intermediate-moment contamination. Hence the control derivative $L := D_q \mathcal{R}(0, 0) : \mathrm{Ctrl}_s \to \mathrm{Err}_s$ has the exact block lower-triangular form
  \begin{equation}
    L = \begin{pmatrix} Q_{s+2} & 0 \\ C & P_s \end{pmatrix},
    \label{eq:block-triangular}
  \end{equation}
  where $C$ is a bounded linear map. By Theorem~\ref{thm:Q-P-invert}(2), $L$ is a continuous linear equivalence with inverse
  \[
    L^{-1} = \begin{pmatrix} Q_{s+2}^{-1} & 0 \\ -P_s^{-1} C Q_{s+2}^{-1} & P_s^{-1} \end{pmatrix}.
  \]
  \item \emph{Quantitative closed-ball contraction and tensor recovery (\code{CollarContraction.lean}, \code{ParametricCorrection.lean}, \code{MatchCuts.lean}, \code{TerminalCorrection.lean}).} For every open neighborhood $S \in \mathcal{N}(0)$ in $X \times \mathrm{Ctrl}_s$, there exists $r > 0$ such that for all sufficiently small $p \in X$ (with the neighborhood of $p$ depending on $S$), the modified Newton map $q \mapsto q - L^{-1}\mathcal{R}(p, q)$ is a $\frac{1}{2}$-contraction on $\overline{B}_r(0) \subset \mathrm{Ctrl}_s$, yielding $q \in \overline{B}_r(0)$ with $(p, q) \in S$ and $\mathcal{R}(p, q) = 0$. Moreover, near $0$, vanishing of the Hodge/trace measurements $\mathcal{R}(p, q) = 0$ recovers full pointwise tensor matching $\Delta K(p, q) = 0$ (\code{Vanishes}) and pure-trace residual $\Delta H(p, q) = t \cdot g$ (\code{PureTrace}) on both stereographic disks at $v = 5/4$ (\code{Correction.match\_cuts}, \code{Correction.endpoint}).
  \item \emph{Normal Ricci trace closure (\code{TerminalNormalTrace.lean}, \code{TerminalFullAngular.lean}).} Whenever $A(x)$ and $A(0)$ both satisfy $\Ric_{00} = 0$ at $v = 5/4$ with matching Stage-0 metric $g_{AB}$ and $\Delta K = 0$, the normal vacuum equation forces $\tr_g(\Delta H) = 0$ (\code{normal\_trace\_difference}). Combined with $\Delta H_{AB} = t \cdot g_{AB}$, we have $2t = \tr_g(t \cdot g) = 0$, hence $t = 0$ and $\Delta H = 0$ identically (\code{terminal\_full\_angular}).
\end{enumerate}
\end{proposition}

\subsection{Positive-Neck Pasting and Physical Mass Restoration}
\label{sec:pasting-physical}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $k \ge 4$, $(M_1, a_1, v_{K,1}, r_1)$, and $\chi_f \in (-1, 1)$. Choose $b \in (-1, 1)$ with $a(b) = \chi_f$ as in~\eqref{eq:oblate-params}, set $n := k + 40$ and $s := n + 5$, and invoke \code{exists\_entranceSetup} (Section~\ref{sec:entrance}) to obtain $\mu_0 > 0$. Set the physical mass threshold
\begin{equation}
  M_0 := \mu_0^{-1} > 0.
\end{equation}
Now fix any $M_f \ge M_0$ and set $\sigma := M_f$, $\mu := \sigma^{-1} \in (0, \mu_0]$, and $a_f := \chi_f M_f = \sigma a(b)$. Proposition~\ref{prop:kerr-cert} immediately establishes Clause~(1) of Theorem~\ref{thm:main}.

For Clause~(2), form the expanding connectors \code{E.connectors} $\mu$ and the 14-window central torsion/budget control \code{E.exists\_control} (Proposition~\ref{prop:central-14}), producing the early vacuum 3-jet \code{E.fullHistory} and the nonlinear affine terminal family \code{E.affineHistory}. Let $S \in \mathcal{N}(0)$ be the neighborhood (\code{hAll} in \code{Solution.lean}) on which all positive-neck joining implications, initial-fit, end-history, and terminal-fit conditions hold. Applying Proposition~\ref{prop:contraction-trace}(2) (\code{Correction.endpoint}) to $S$ yields $\varepsilon > 0$ such that every $t \in (0, \varepsilon)$ gives $p = (t, 0) \in X$ and $q \in \mathrm{Ctrl}_s$ with $(p, q) \in S$, $\Delta K = 0$, and $\Delta H = 0$ at $v = 5/4$ (by Proposition~\ref{prop:contraction-trace}(3)). Explicitly choose the positive affine neck parameter
\begin{equation}
  \alpha := \frac{\min(\varepsilon,\, e^{-\kappa(b)})}{2} \in \bigl(0,\, \text{\code{killingTime}}\,\kappa(b)\,0\bigr),
  \label{eq:neck-choice}
\end{equation}
and set $x := ((\alpha, 0), q) \in S$; the strict inequalities $0 < \alpha < e^{-\kappa(b)}$ then activate all joining and endpoint implications inside $S$.

\paragraph{Positive-neck overlap pasting (\code{PositiveNeckJoin.lean}).}
Define the exponential neck reparameterization $v_{\mathrm{neck}}(v) := \alpha\,e^{\kappa(b)(v - 20)}$ and gauge-transform the late affine family via $\text{\code{E.lateHistory}} := \text{\code{gaugeJet}}\,\alpha^{-1}\,v_{\mathrm{neck}}(\text{\code{E.affineHistory}})$ on $(39/2,\, v_{\mathrm{hi}}(\alpha))$ where $v_{\mathrm{hi}}(\alpha) := 20 + \frac{3}{2} - \bigl(1 + \frac{\log\alpha}{\kappa(b)}\bigr) > 21$. Both \code{E.fullHistory} and \code{E.lateHistory} satisfy $\Ric = 0$ and $\partial_u \Ric = 0$ along $\{u = 0\}$ on the overlap $(39/2, 41/2)$ around $v = 20$; the exact Jacobian-weight identity $\sqrt{v_{\mathrm{neck}}'(v)}\,\alpha^{-1/2}\,\kappa(b)^{-1/2} = e^{\kappa(b)(v - 20)/2}$ matches their Stage-0 fields on $(39/2, 41/2)$ (\code{late\_neck\_seed}) while all 9 slice fields match at $v = 20$ (\code{late\_neck\_incoming}). By vacuum jet uniqueness (Proposition~\ref{prop:jet-solver}(ii)), all 19 coefficient fields of \code{E.fullHistory} and \code{E.lateHistory} coincide identically on $(39/2, 41/2)$, so splicing at $v = 20$ yields a single $C^k$ unit-final-mass vacuum 3-jet \code{E.joinedHistory} on $(-4 - \delta_L/2,\, v_{\mathrm{hi}}(\alpha))$ (\code{joined\_history\_spec}).

\paragraph{Endpoint two-jet matching and physical Kerr homothety (\code{NativeEndGauge.lean}, \code{EntrancePhysical.lean}, \code{UnitEndCollar.lean}, \code{PhysicalJoined.lean}, \code{AssembledPhysical.lean}).}
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item At the initial cut $v = -4$, \code{entrancePhysical\_match} undoes the entrance normal scaling $e^{-2L}$ and dilates by $\sigma = M_f$ (canceling $\mu = M_f^{-1}$ via $\sigma\mu = 1$), producing via Proposition~\ref{prop:osculating-collars}(2) an orientation-preserving local $C^k$ collar diffeomorphism $\Phi_1$ matching the full 4D metric two-jet of $g_{K,\pm}^{M_1, a_1}$ at the exterior Boyer--Lindquist sphere $(v_{K,1}, r_1)$ with $\partial_v r > 0$.
  \item At the unit-mass horizon end, shifting the matched cut from $v = 5/4$ to $v = 1$ via $J_{\mathrm{end}} := \text{\code{gaugeJet}}\bigl(e^{-\kappa(b)/4},\, v \mapsto v + \tfrac{1}{4},\, J_{\mathrm{native}}\bigr)$ (\code{NativeEndGauge.lean}) and feeding the bridge's solved terminal $(w_1, w_2)$ into Proposition~\ref{prop:osculating-collars}(1) (\code{unit\_end\_match}, using matching of $b_{1A}$ from \code{NativeTerminalFit.lean} together with $\Delta K = 0$ and $\Delta H = 0$) produces an orientation-preserving local $C^k$ osculating cubic collar diffeomorphism $\Phi_3$ matching the full 4D two-jet of the unit-mass Kerr horizon $g_{K,\pm}^{1, a(b)}$ along an open collar of $v = 1$.
  \item Finally, writing $A(c, d, e)(u, v, X, Y) := (c u,\, d v + e,\, X,\, Y)$ with
  \begin{equation}
    e_{\mathrm{off}} := \frac{81}{4} - \left(1 + \frac{\log\alpha}{\kappa(b)}\right), \qquad
    c_1 := \alpha\,e^{-\kappa(b)/4}\,e^{-2L},
  \end{equation}
  \code{physicalHistory} applies the global positive affine coordinate change $v \mapsto \sigma^{-1} v + e_{\mathrm{off}}$, positive normal scaling, and uniform length dilation $\sigma$ to \code{E.joinedHistory}, sending the initial cut to $v_1 := \sigma(-4 - e_{\mathrm{off}})$ and the final horizon cut to $v_3 := \sigma = M_f$ ($v_1 < v_3$), with common collar half-width $\delta := \sigma \min(\text{\code{initialWidth}},\, 1/16)$. Setting
  \begin{equation}
    \Psi_1 := \Phi_1 \circ A(c_1,\, \sigma^{-1},\, e_{\mathrm{off}}), \qquad
    \Psi_3 := D_\sigma \circ \Phi_3 \circ A(1,\, \sigma^{-1},\, 0)
    \label{eq:final-diffeos}
  \end{equation}
  (where the $\sigma^{-1}$ pre-composition cancels the $\sigma$ factor of $D_\sigma$ in Proposition~\ref{prop:homothety}, preserving $\partial_v v_K = 1$ and $(D\Psi_3)(\partial_v) = \xi_{\cH}^{M_f, a_f}$; \code{assembled\_physical\_bridge}) produces the global $C^k$ two-chart characteristic vacuum bridge $(g, U)$ on $\cH_{[v_1, v_3]}$ together with both full 4D spacetime metric two-jet matchings to $(M_1, a_1)$ and $(M_f, a_f)$. \qedhere
\end{itemize}
\end{proof}

\section{Formalization and Machine-Checked Verification}
\label{sec:formalization}

The complete proof of Theorem~\ref{thm:main} is formally verified in Lean~4 (\modpath{leanprover/lean4:v4.35.0}, Mathlib revision \modpath{56a005855ea17e0b0958f73ec801ae140b0a1679}) in the Truth Mines package \modpath{TruthMines.Results.SubextremalKerrHorizonGluing}~\cite{TruthMinesSubextremalKerr2027}, pinned at commit \modpath{3d397e7f4f26f31b48ce9d21e56c9cdd17ae9b97} (package directory tree SHA \modpath{0167b2f542da922d37a66522cb8cea8d140e870b}).

\subsection{Package Architecture, Dependencies, and Axiom Audit}
\label{sec:audit}

The package comprises 366 Lean modules totaling 119,058 lines of Lean source (including the 467-line self-contained specification \code{Statement.lean} and the 104-line assembly file \code{Solution.lean}), with all 366 modules transitively reachable from \code{Solution.lean}. Outside Mathlib (which supplies \modpath{UniformSpace.Completion}, the Lax--Milgram theorem, the compact Fredholm alternative, Banach's contraction mapping theorem, and \code{ContDiff} calculus), the package has five direct external Truth Mines imports (59 transitive external Truth Mines files in total):
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item \modpath{TruthMines.Core.Analysis.ODE.VolterraResolvent} (providing the zero-loss smooth-parameter Banach Volterra resolvent used by \code{solveLinearVODE});
  \item four stereographic and 4D curvature utility modules from \code{TruthMines.\allowbreak Results.\allowbreak BlackHoleUniqueness} (\code{PolarCharts4}, \code{Calculus4}, \code{ChartPullback4}, and \code{TwiceContractedBianchi}).
\end{itemize}
Source inspection confirms zero \code{import all} declarations, zero \code{sorry}, zero custom \code{axiom} declarations, and zero \code{native\_decide} calls (finite symbolic identities in the mode-jet reduction are checked inside the Lean kernel via \code{decide +kernel} in 61 places). The public entry point \code{Solution.lean} exports
\begin{center}
  \code{theorem subextremal\_kerr\_event\_horizon\_characteristic\_gluing :}\\
  \code{Claim.subextremal\_kerr\_event\_horizon\_characteristic\_gluing}
\end{center}
Running the compiled-environment build and axiom audit commands
\begin{quote}\raggedright
  \code{lake build TruthMines.Results.SubextremalKerrHorizonGluing.Solution}\\
  \code{python3 tools/verify\_lean.py -\/-compiled -\/-require-compiled}\\
  \qquad\code{TruthMines/Results/SubextremalKerrHorizonGluing/Solution.lean}
\end{quote}
reports that \code{subextremal\_kerr\_event\_horizon\_characteristic\_gluing} depends strictly on the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Scope and Trust Boundary}
\label{sec:trust-boundary}

Three features of the formal statement are recorded explicitly:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Direct 4D geometric definitions.} The Levi-Civita connection, Riemann and Ricci tensors, covariant derivative $\nabla\Ric$, Lorentzian signature $(-,+,+,+)$ via~\eqref{eq:spacelike3}, Killing Lie derivative, surface-gravity equation $\nabla_{\xi_{\cH}}\xi_{\cH} = \kappa_{\cH}\xi_{\cH}$, double-null gauge including $(g^{-1})^{uu} = 0$, and full 4D Fr\'echet two-jet matching are defined directly from Mathlib calculus and linear algebra in \code{Statement.lean} without surrogate axioms or proxy formulas.
  \item \emph{Fixed-spin subextremal event-horizon scope.} Theorem~\ref{thm:main} covers every fixed subextremal spin ratio $|\chi_f| < 1$ on the horizon $\{r = r_+(M_f, a_f)\}$ with $M_0$ allowed to depend on $(k, M_1, a_1, v_{K,1}, r_1, \chi_f)$; non-horizon target radii $R_f \neq r_+$, global causal horizon identification, and uniformity as $|\chi_f| \to 1$ lie outside the claim.
  \item \emph{Characteristic data versus off-hypersurface slab evolution.} Along $\cH = \{u = 0\}$, $\Ric(g) = 0$ and $\nabla\Ric(g) = 0$ hold identically and match the full 4D spacetime two-jets of both Kerr ends with $C^k$ tangential regularity ($k \ge 4$; see Remark~\ref{rem:sphere-data-dict}). Off $\{u = 0\}$, $g$ realizes the solved hypersurface 3-jet rather than an off-hypersurface vacuum spacetime; passing from characteristic gluing data to a local 4D vacuum slab evolution requires separate transverse-data construction, corner compatibility, and Sobolev regularity arguments as in Luk~\cite[Theorem~1]{Luk2012} and Czimek~\cite[\S 12.4]{Czimek2026}.
\end{enumerate}

\subsection{Theorem-to-Declaration Correspondence}
\label{sec:correspondence}

Table~\ref{tab:correspondence} maps the main definitions, lemmas, propositions, and theorems of this paper to primary public Lean~4 declarations in \modpath{TruthMines.Results.SubextremalKerrHorizonGluing} (and companion namespaces under \modpath{TruthMines.SubextremalKerrHorizonGluing}) at commit \modpath{3d397e7f4f26f31b48ce9d21e56c9cdd17ae9b97}.

{\small
\begin{longtable}{@{} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.65\textwidth} @{}}
\caption{Selected public Lean~4 declarations corresponding to the mathematical results of this paper (package \code{TruthMines.Results.SubextremalKerrHorizonGluing}, commit \code{3d397e7f4f26f31b48ce9d21e56c9cdd17ae9b97}).}
\label{tab:correspondence}\\
\toprule
Paper result & Selected Lean~4 declarations and modules \\
\midrule
\endfirsthead
\toprule
Paper result & Selected Lean~4 declarations and modules \\
\midrule
\endhead
\midrule
\multicolumn{2}{r}{\emph{Continued on next page}} \\
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main} (Main specification \& proof) &
  \code{Claim.subextremal\_kerr\_event\_horizon\_characteristic\_gluing} (\code{Statement.lean}), \code{subextremal\_kerr\_event\_horizon\_characteristic\_gluing} (\code{Solution.lean}) \\
Definitions~\ref{def:target-horizon}--\ref{def:bridge} (4D geometric predicates) &
  \code{kerrIngoingPolarMetric4}, \code{IsSubextremalKerrTargetHorizon4}, \code{CharacteristicVacuumBridge4}, \code{MatchesMetricTwoJetAlong4}, \code{MapsStartToBoyerLindquistSphere4}, \code{MapsEndToSubextremalKerrHorizon4} (\code{Statement.lean}) \\
Oblate spin parameterization~\eqref{eq:oblate-params} &
  \code{exists\_unitKerrSpin\_eq} (\code{SpinRange.lean}), \code{unitKerrSpin}, \code{unitKerrRPlus}, \code{unitKerrKappa}, \code{unitKerrOmH} (\code{SubextremalTeukolskyInvert.lean}) \\
Proposition~\ref{prop:kerr-cert} (Kerr vacuum, Killing \& surface gravity) &
  \code{satisfiesEinsteinVacuum4\_kerrIngoingPolarMetric4} (\code{KerrPolarVacuum.lean}), \code{isKilling\_horizonGenerator}, \code{covDerivVec4\_horizonKillingPolarVec4\_on\_horizon}, \code{targetHorizon} (\code{KerrHorizon.lean}) \\
Proposition~\ref{prop:homothety} (Kerr mass homothety) &
  \code{kerrMassHomothety}, \code{kerrRadius\_scale}, \code{kerrAngularVelocity\_scale} (\code{KerrMassHomothety.lean}) \\
Proposition~\ref{prop:jet-solver} (19-field 3-jet, 8-stage solver \& uniqueness) &
  \code{doubleNullMetric4}, \code{isLorentzianMatrix4\_doubleNullMetric4} (\code{DoubleNullBridge4.lean}), \code{DoubleNullJetData4}, \code{jetDoubleNullMetric4} (\code{NullJetData.lean}), \code{solveDoubleNullVacuumJet}, \code{solveDoubleNullVacuumJet\_spec} (\code{VacuumTransport.lean}), \code{unique\_doubleNullJet\_on\_ray\_open} (\code{JetUniqueness.lean}) \\
Proposition~\ref{prop:osculating-collars} (Osculating cubic collars) &
  \code{horizonOutgoingSliceData4}, \code{horizonCollarEnd\_spec} (\code{HorizonCollar.lean}), \code{boyerLindquistCollarEnd\_spec} (\code{KerrDoubleNullEnds.lean}) \\
Sobolev scale, uniformization \& Hodge identities~\eqref{eq:round-hodge} &
  \code{SphereH} (\code{SphereCompletion.lean}), \code{SphereEvenL2H} (\code{RoundPrincipal.lean}), \code{thetaRadialPsi} (\code{SubextremalTeukolsky.lean}), \code{round\_spin2\_hodge\_identities} (\code{SubextremalTeukolskyInvert.lean}), \code{eq\_zero\_of\_divDiv\_curlDiv\_eq\_zero} (\code{KernelRegularity.lean}), \code{unifPullSym2CLM}, \code{unifPullScalarCLM}, \code{unifPushWeightedTracefreeCLM}, \code{unifPushTraceCLM} (\code{KillingTensors.lean}), \code{subextremalQShearCLM}, \code{subextremalPSubCLM} (\code{OperatorCovariance.lean}) \\
Proposition~\ref{prop:compact-fredholm} (Compactness \& Fredholm reduction) &
  \code{qShearPrincipalEquiv}, \code{pSubPrincipalEquiv} (\code{RoundPrincipal.lean}), \code{isCompactOperator\_subextremalQShearCLM\_sub\_principal}, \code{isCompactOperator\_subextremalPSubCLM\_sub\_principal} (\code{SubextremalTeukolskyCompact.lean}), \code{qShearEquivOfModes}, \code{pSubEquivOfModes} (\code{SubextremalTeukolskyKernel.lean}) \\
Proposition~\ref{prop:mode-reduction} (Mode separation \& lapse elimination) &
  \code{FirstMoment.reduce}, \code{FirstMoment.lapse}, \code{PairEquation.swap} (\code{LatitudeSystem.lean}) \\
Lemma~\ref{lem:euler-rigidity} (Euler estimate \& $bm = 0$ rigidity) &
  \code{euler\_bound} (\code{LatitudeEuler.lean}), \code{four\_bound}, \code{coupled\_zero} (\code{LatitudeFour.lean}) \\
Lemma~\ref{lem:phase-sign} (Rotational phase positivity) &
  \code{coupling\_sign} (\code{LatitudePhase.lean}) \\
Theorem~\ref{thm:Q-P-invert} (Boundary-flux rigidity \& $Q_s^{-1}, P_s^{-1}$) &
  \code{weighted\_flat\_fourth}, \code{flux\_deriv}, \code{balance\_rigidity}, \code{rotating\_zero} (\code{LatitudeRotation.lean}), \code{even\_zero}, \code{first\_moment\_kernel}, \code{second\_moment\_kernel} (\code{LatitudeKernel.lean}), \code{firstMomentEquiv} (\code{FirstMomentEquiv.lean}), \code{secondMomentEquiv} (\code{SecondMomentEquiv.lean}) \\
Section~\ref{sec:entrance} (Entrance setup, area junction \& tail) &
  \code{join\_left\_collar} (\code{AreaJunction.lean}), \code{backwardMotion\_spec} (\code{GeneralBackwardOptics.lean}), \code{exists\_entranceSetup} (\code{EntranceSetup.lean}) \\
Proposition~\ref{prop:central-14} (14-window central torsion \& budget control) &
  \code{inverse\_spec} (\code{TorsionInverse.lean}), \code{annularCoeff\_spec} (\code{AnnularTorsion.lean}), \code{exact\_central\_control} (\code{CentralExactControl.lean}) \\
Proposition~\ref{prop:contraction-trace} (Block contraction, cut recovery \& trace closure) &
  \code{collarCorrection} (\code{CollarContraction.lean}), \code{correct} (\code{ParametricCorrection.lean}), \code{solve} (\code{BlockCorrection.lean}), \code{small} (\code{KerrCorrection.lean}), \code{Pencil.quiet} (\code{IntermediateCancellation.lean}), \code{Correction.match\_cuts} (\code{MatchCuts.lean}), \code{Correction.endpoint} (\code{TerminalCorrection.lean}), \code{normal\_trace\_difference} (\code{TerminalNormalTrace.lean}), \code{terminal\_full\_angular} (\code{TerminalFullAngular.lean}) \\
Section~\ref{sec:pasting-physical} (Positive-neck pasting \& physical assembly) &
  \code{joined\_history\_spec} (\code{PositiveNeckJoin.lean}), \code{entrancePhysical\_match} (\code{EntrancePhysical.lean}), \code{unit\_end\_match} (\code{UnitEndCollar.lean}), \code{physicalHistory\_spec} (\code{PhysicalJoined.lean}), \code{assembled\_physical\_bridge} (\code{AssembledPhysical.lean}) \\
\end{longtable}
}

\bibliographystyle{alpha}
\bibliography{references}

\end{document}